\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{184D63}
\definecolor{pluscol}{HTML}{184D63}
\definecolor{minuscol}{HTML}{B4552D}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta,decorations.pathmorphing}
\usepackage{booktabs,array}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Transverse correlations of the XXZ chain and split edges in the critical six-vertex model},pdfauthor={Yan Ru Pei},pdfkeywords={XXZ spin chain, six-vertex model, Luttinger liquid, Coulomb gas, magnetic operators, compactified free field}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\dd}{\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\one}{\mathbf 1}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\HS}{\mathrm{HS}}

\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\Ppl}{\mathbb P_{\mathrm{pl}}}

\newcommand{\cK}{\mathcal K}
\newcommand{\cA}{\mathcal A}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}

\newcommand{\cS}{\mathcal S}

\newcommand{\TT}{\mathbb T}

\newcommand{\inp}[1]{\textup{(#1)}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}
\newtheorem{maincor}[main]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\cE}{\mathcal E}
\newcommand{\cL}{\mathcal L}
\newcommand{\cT}{\mathcal T}
\newcommand{\cH}{\mathcal H}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cW}{\mathcal W}
\newcommand{\cO}{\mathcal O}
\newcommand{\zpl}{\zeta_{\mathrm{pl}}}

\title{\bfseries Transverse correlations of the XXZ chain and\\split edges in the critical six-vertex model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 2026\\[2pt]\normalsize\href{https://doi.org/10.5281/zenodo.25583122}{doi:10.5281/zenodo.25583122}}
\begin{document}
\maketitle
\begin{abstract}
We study the ground state of the XXZ chain at a fixed anisotropy \(\frac12\le\Delta'<1\), with \(K=\pi/(2\pi-2\arccos\Delta')\). We prove that the transverse correlation \(t(r)=(-1)^r\langle S^+_0S^-_r\rangle\) satisfies \(t(\lambda r)/t(r)\to\lambda^{-1/(2K)}\) for every \(\lambda>0\). The correlations of any fixed number of spin flips at large distances, divided by one factor \(t(R)^{1/2}\) for each flip, converge to the products of powers of the distances that the Coulomb gas predicts. At \(\Delta'=\frac12\) we also prove that \(r^{2/3}t(r)\) converges to \(9\,\Gamma(2/3)^2/(4\pi^{2/3}\Gamma(1/3)^2)\), the value predicted by Lukyanov and Zamolodchikov. A spin flip of the chain is a split edge of the six-vertex model with weights \(a=b=1\) and \(\sqrt3\le c<2\), that is, a point around which the height function increases or decreases by two. We prove that the correlations of any fixed number of split edges converge, on tori of any aspect ratio, to the magnetic correlations of the compactified free field, and that in the plane they converge to rotation invariant products. The proof combines a bound for many split edges by reflection positivity, the limit of the height near one split edge, the comparison of the two directions of a torus, and an exchange argument between two tori. The inputs that have not been refereed are our earlier papers on the torus without split edges and on odd rings, and the preprints on which the first of them rests, namely arXiv:2603.06268, arXiv:2610.07454, an OpenAI manuscript on the plane limit, and our note on the uniqueness of the plane law.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The transverse correlations of the chain}\label{ssec:chain}

For even \(N\) consider the spin-\(\frac12\) chain on the ring \(\Z/N\Z\),
\begin{equation}\label{eq:Ham}
 \cH_N=\sum_{j\in\Z/N\Z}\bigl(S^x_jS^x_{j+1}+S^y_jS^y_{j+1}+\Delta' S^z_jS^z_{j+1}\bigr),\qquad \tfrac12\le\Delta'<1,
\end{equation}
where \(S^x,S^y,S^z\) are the spin matrices with eigenvalues \(\pm\frac12\), and \(S^\pm=S^x\pm\ii S^y\). The lowest eigenvalue of \(\cH_N\) on the states with \(\sum_jS^z_j=k\) is simple. Let \(\langle\cdot\rangle_N\) be the expectation in the lowest state with \(\sum_jS^z_j=0\), and let \(\langle\cdot\rangle\) be its limit as \(N\to\infty\) through even numbers. For all local observables the existence of this limit is known. It follows from the condensation of the Bethe roots proved by Kozlowski \cite{Koz}, and Ryan \cite[Theorem~1.1]{Ryan} proved it without the Bethe ansatz. Throughout,
\begin{equation}\label{eq:K}
 \theta=\pi-\arccos\Delta'\in[\tfrac{2\pi}3,\pi),\qquad \alpha=\frac\theta\pi\in[\tfrac23,1),\qquad K=\frac\pi{2\theta}=\frac1{2\alpha}\in(\tfrac12,\tfrac34].
\end{equation}
The anisotropy is fixed. All constants and rates of convergence may depend on it.

\begin{main}[Spin flips]\label{thm:chain}
Let \(\frac12\le\Delta'<1\) be fixed, and let \(t(r)=(-1)^r\langle S_0^+S_r^-\rangle\) for integers \(r\ge1\).
\begin{enumerate}
\item[\textup{(a)}] We have \(t(r)>0\) for all \(r\). As \(r\to\infty\),
\begin{equation*}
 \frac{t(\lfloor\lambda r\rfloor)}{t(r)}\longrightarrow\lambda^{-1/(2K)}
\end{equation*}
uniformly for \(\lambda\) in compact subsets of \((0,\infty)\). In particular \(\langle S_0^+S_r^-\rangle=(-1)^r\,r^{-1/(2K)+o(1)}\).
\item[\textup{(b)}] Let \(z_1,\dots,z_p\) be distinct real numbers and \(\sigma_1,\dots,\sigma_p\in\{+,-\}\). Let \(x_i\) be integers that depend on \(R\), with \(x_i/R\to z_i\) as \(R\to\infty\). If there are as many signs \(+\) as signs \(-\), then
\begin{equation}\label{eq:chainproduct}
 t(R)^{-p/2}\ \prod_{i=1}^p(-1)^{x_i}\,\Bigl\langle\prod_{i=1}^pS^{\sigma_i}_{x_i}\Bigr\rangle\longrightarrow\prod_{i<j}|z_i-z_j|^{\sigma_i\sigma_j/(2K)} .
\end{equation}
Otherwise the correlation on the left is zero.
\item[\textup{(c)}] At \(\Delta'=\frac12\), where \(K=\frac34\),
\begin{equation}\label{eq:A}
 r^{2/3}\,t(r)\longrightarrow A=\frac{9\,\Gamma(2/3)^2}{4\,\pi^{2/3}\,\Gamma(1/3)^2}=0.26800\ldots
\end{equation}
\end{enumerate}
\end{main}

Here \(\sigma_i\sigma_j=\pm1\) is the product of the signs. The exponent \(1/(2K)\) was found by Luther and Peschel \cite{LP}. The number \(A\) was predicted by Lukyanov and Zamolodchikov \cite[(20), (30)--(32)]{LZ} from a conjecture on the sine-Gordon model, see also \cite[(4.1)]{LT}. The number is not new, but we know of no earlier proof. For \(\Delta'>\frac12\) our result is weaker than a power law. It does not exclude a slowly varying factor in \(t(r)\), and it does not give a constant.

In \cite[Theorem~6]{PeiT} we proved two other statements about the same chain. The lowest energies \(\mathcal E_k(N)\) with \(\sum_jS_j^z=k\) satisfy
\begin{equation*}
 \lim_{N\to\infty}N\bigl(\mathcal E_1(N)+\mathcal E_{-1}(N)-2\mathcal E_0(N)\bigr)=\frac{\pi v}K,\qquad v=\frac{\pi\sin\zeta}{2\zeta},\quad\zeta=\pi-\theta,
\end{equation*}
and the variance of \(\sum_{j=1}^nS^z_j\) in the infinite chain is \((\frac K{\pi^2}+o(1))\log n\). So the same number \(K\) now appears in three places: in the energies of finite rings, in the fluctuations of \(S^z\), and in the exponent of the transverse correlation. In physics the first limit is read as the inverse of the compressibility of the infinite chain, and \(v\) as the velocity of the low excitations. With this reading these are the relations that Haldane found for the anisotropic Heisenberg chain \cite{Hal80} and for one-dimensional quantum fluids \cite{Hal}. As in \cite{PeiT}, we prove neither the identification with the compressibility nor that \(v\) is a velocity.

\subsection{Split edges on the torus and in the plane}\label{ssec:split}

Let \(N,M\ge4\) be integers with \(N\) even, and let \(\TT_{N,M}=(\Z/N\Z)\times(\Z/M\Z)\) be the square grid on the torus. An arrow configuration orients every edge so that each vertex has two incoming and two outgoing edges. We take the weights \(a=b=1\). So a vertex has weight \(c\) if its two horizontal arrows both point towards it or both point away from it, and weight \(1\) otherwise. We fix
\begin{equation}\label{eq:angles}
 \sqrt3\le c<2,\qquad \Delta=1-\frac{c^2}2=\cos\theta\in(-1,-\tfrac12] .
\end{equation}
This is the same \(\theta\) as in \eqref{eq:K} if \(\Delta'=-\Delta\). The partition function \(Z_{N,M}\) is the sum over arrow configurations of the product of the vertex weights.

A \emph{split edge}, or \emph{defect}, is an edge whose two halves carry opposite arrows. If both halves point away from the midpoint, it is a \emph{source} and has charge \(\sigma=+1\). If both halves point towards the midpoint, it is a \emph{sink} and has charge \(\sigma=-1\). The split edge itself has weight one. At a vertex the ice rule and the weights refer to the half edges at this vertex. For a finite set \(S\) of edges with charges let \(Z_{N,M}(S)\) be the sum of the weights of the arrow configurations in which exactly the edges of \(S\) are split, with the given charges. We put
\begin{equation}\label{eq:zeta}
 \zeta_{N,M}(S)=\frac{Z_{N,M}(S)}{Z_{N,M}} .
\end{equation}
Every vertex has as many incoming as outgoing arrows, so \(\zeta_{N,M}(S)=0\) unless \(S\) is \emph{neutral}, that is, \(\sum\sigma_i=0\). The position of a split edge is its midpoint. If the face to the left of an arrow is one unit higher than the face to its right, then the height increases by \(2\sigma\) along a small counterclockwise circle around a split edge of charge \(\sigma\). In the language of the Coulomb gas a split edge carries a magnetic charge.

Let \(T\) be the row-to-row transfer matrix on rows of \(N\) vertical arrows, and let \(T_k\) be its block on the rows with \(N/2-k\) up arrows. Let \(v_k\) be the positive unit eigenvector of \(T_k\) for its largest eigenvalue. We measure defects in units of
\begin{equation}\label{eq:FN}
 F_N=\langle v_{-1},S_0^+v_0\rangle>0 ,
\end{equation}
where \(S_0^+\) turns a down arrow at the column \(0\) into an up arrow. An up arrow is an up spin.

The limit is written with the theta function \(\vartheta_1(v|\ii\tau)=2\sum_{n\ge0}(-1)^n\ee^{-\pi\tau(n+1/2)^2}\sin((2n+1)\pi v)\). Let \(\TT_\tau=\R^2/(\Z\times\tau\Z)\). For distinct points \(w_i=(u_i,y_i)\in\TT_\tau\) and charges \(\sigma_i\), \(1\le i\le p\), with \(\sum_i\sigma_i=0\) let
\begin{equation}\label{eq:UY}
 \mathsf U=\sum_i\sigma_iu_i,\qquad \mathsf Y=\sum_i\sigma_iy_i ,
\end{equation}
and
\begin{equation}\label{eq:E}
 \cE_\tau(w,\sigma)=\prod_{i<j}\left|\frac{2\pi\,\vartheta_1\bigl(u_i-u_j+\ii(y_i-y_j)\big|\ii\tau\bigr)}{\vartheta_1'(0|\ii\tau)}\right|^{\alpha\sigma_i\sigma_j}
 \frac{\sum_{k\in\Z}\ee^{-\theta(\tau k^2+2k\mathsf Y)}}{\sum_{k\in\Z}\ee^{-\theta\tau k^2}}\
 \frac{\sum_{j\in\Z}\ee^{-\pi^2\tau j^2/\theta}\cos2\pi j\mathsf U}{\sum_{j\in\Z}\ee^{-\pi^2\tau j^2/\theta}} .
\end{equation}
This is a positive and continuous function of the distinct points. It does not depend on the choice of representatives of the points in \(\R^2\), see Lemma~\ref{lem:E}. If \(\sum_i\sigma_i\ne0\) we put \(\cE_\tau(w,\sigma)=0\).

\begin{main}[Split edges on the torus]\label{thm:torus}
Let \(N,M\) be even, \(N,M\to\infty\) and \(M/N\to\tau\in(0,\infty)\). Let \(S\) consist of \(p\) split edges, horizontal or vertical, with fixed charges \(\sigma_i\), whose midpoints divided by \(N\) converge to distinct points \(w_1,\dots,w_p\) of \(\TT_\tau\). Then
\begin{equation}\label{eq:torusmain}
 F_N^{-p}\,\zeta_{N,M}(S)\longrightarrow\cE_\tau(w,\sigma)\qquad\text{and}\qquad\frac{F_M^2}{F_N^2}\longrightarrow\tau^{-\alpha}.
\end{equation}
\end{main}

The right side of \eqref{eq:torusmain} is the correlation of magnetic operators of charge \(\pm1\) in the compactified free field with action \(\frac\theta4\int|\nabla\varphi|^2\) for a field \(\varphi\) with values in \(\R/2\Z\). The sum over \(k\) comes from the periods of the field in the first direction, and the sum over \(j\) comes from those in the second direction after Poisson summation.

\begin{main}[Split edges in the plane]\label{thm:plane}
\begin{enumerate}
\item[\textup{(a)}] For every finite set \(S\) of split edges of \(\Z^2\) with charges, \(\zeta_{N,M}(S)\) converges to a limit \(\zpl(S)\) as \(N,M\to\infty\) through even numbers in any way.
\item[\textup{(b)}] For integers \(r\ge1\) let \(\beta(r)=\zpl(S)\), where \(S\) consists of a source and a sink on two vertical edges in the same row at distance \(r\). Then \(\beta(r)>0\), and as \(r\to\infty\)
\begin{equation}\label{eq:regvar}
 \frac{\beta(\lfloor\lambda r\rfloor)}{\beta(r)}\longrightarrow\lambda^{-\alpha}\quad\text{uniformly for \(\lambda\) in compact subsets of \((0,\infty)\)}.
\end{equation}
If \(N\) is even and \(r/N\to\rho\in(0,\infty)\), then \(\beta(r)/F_N^2\to(2\pi\rho)^{-\alpha}\).
\item[\textup{(c)}] Let \(z_1,\dots,z_p\) be distinct points of \(\R^2\), and let \(\sum_i\sigma_i=0\). Let \(S_R\) consist of \(p\) split edges, horizontal or vertical, with charges \(\sigma_i\) and midpoints \(Rz_i+o(R)\). Then, as \(R\to\infty\) through integers,
\begin{equation}\label{eq:planeproduct}
 \beta(R)^{-p/2}\,\zpl(S_R)\longrightarrow\prod_{i<j}|z_i-z_j|^{\alpha\sigma_i\sigma_j}.
\end{equation}
\end{enumerate}
\end{main}

By (c) with \(p=2\), one source and one sink at Euclidean distance \(R(1+o(1))\) have the correlation \(\beta(R)(1+o(1))\) in every direction and for all positions of the two edges. So the limit is rotation invariant.

\begin{main}[The constant at \(\Delta=-\frac12\)]\label{thm:constant}
Let \(c=\sqrt3\), so \(\theta=\frac{2\pi}3\) and \(\alpha=\frac23\). Let \(\kappa=2^{-2/3}\Gamma(\frac23)/\Gamma(\frac43)=0.95527\ldots\), and let \(A=\kappa^2(2\pi)^{-2/3}\) be the number in \eqref{eq:A}. Then
\begin{equation*}
 N^{1/3}F_N\to\kappa\quad(N\text{ even}),\qquad R^{2/3}\beta(R)\to A,\qquad R^{p/3}\,\zpl(S_R)\to A^{p/2}\prod_{i<j}|z_i-z_j|^{\frac23\sigma_i\sigma_j}
\end{equation*}
for \(S_R\) as in Theorem~\textup{\ref{thm:plane}(c)}.
\end{main}

Theorem~\ref{thm:chain} is the case of defects on vertical edges in one row, because the lowest state of the chain is, up to signs, the vector \(v_0\). For finite rings the same argument gives the following.

\begin{maincor}[Rings]\label{cor:ring}
Let \(N\to\infty\) through even numbers, and let \(x_1,\dots,x_p\in\Z/N\Z\) with \(x_i/N\to u_i\), where the \(u_i\) are distinct points of \(\R/\Z\), and let \(\sum_i\sigma_i=0\). Then
\begin{equation*}
 F_N^{-p}\ \prod_{i=1}^p(-1)^{x_i}\,\Bigl\langle\prod_{i=1}^pS_{x_i}^{\sigma_i}\Bigr\rangle_N\longrightarrow\prod_{i<j}|2\sin\pi(u_i-u_j)|^{\sigma_i\sigma_j/(2K)} .
\end{equation*}
At \(\Delta'=\frac12\) this gives \(N^{2/3}(-1)^r\langle S_0^+S_r^-\rangle_N\to A\,(\pi/\sin\pi u)^{2/3}\) if \(r/N\to u\in(0,1)\).
\end{maincor}

\subsection{Background}\label{ssec:background}

The description of the chain by a free field and the exponents go back to Luther and Peschel \cite{LP} and Haldane \cite{Hal80,Hal}. In the exact approach the asymptotics of products of \(S^\pm\) along the chain were derived by Kitanine, Kozlowski, Maillet and Terras \cite[(3.12), (3.15) and Section~4.2]{KKMT}. Their formula is \eqref{eq:chainproduct} and Corollary~\ref{cor:ring}, with a constant given by a matrix element between lowest states. They assume the asymptotic form of the matrix elements and of the spectrum, and they do not claim a proof. Kozlowski and Maillet \cite{KM} derive a free boson description for a class of chains from similar hypotheses. The relation between constants and the matrix elements of lowest states is also discussed in \cite{SGCI} and \cite[Section~2]{LT}. The value of \(A\) agrees with the numerical results of Hikihara and Furusaki \cite[Table~I]{HF}, and Sato and Shiroishi \cite{SS} compared it with exact correlations up to distance five.

On the rigorous side, Ryan \cite[Theorem~1.1]{Ryan} proved upper and lower bounds by powers of the distance for the transverse correlation in the range \(-\frac12\le\Delta'\le1\), without identifying the exponents. He also represents correlations of the chain by the six-vertex model with sources and sinks in one row, and he proves that the ratios \eqref{eq:zeta} for such sets converge in infinite volume \cite[Proposition~3.1 and its proof]{Ryan}. This gives the limit in Theorem~\ref{thm:plane}(a) for vertical edges in one row if first \(M\to\infty\) and then \(N\to\infty\). For limits in any order he treats the cylinder with flat boundary conditions. In the mirror model his bounds by powers hold for two edges in any position \cite[Theorem~1.3]{Ryan}. The identity between spin flips and split edges is standard. As far as we know, the exponent, the rotation invariance and the products were proved for \(-1<\Delta'<1\) only at the free-fermion point \(\Delta'=0\). There the pair correlation in one row is due to McCoy \cite{McCoy}, and Dub\'edat \cite[Theorem~28]{Dim} proved the products for monomers in the dimer model. Ciucu \cite{Ciu1,Ciu2} studied gaps in dimer systems. Near the free-fermion point, for weak interaction, renormalization group methods give the exponents of local fermionic observables and of a pair of neighbouring spin flips \cite{BM,BFM,Fal,GMT}. The single flip is not treated there, see the remarks in \cite[p.~2]{GT}. For physical arguments and numerical results on monomers in interacting dimer models see \cite{AIJMP}.

Dub\'edat \cite[pp.~21--22]{Dub} describes the split edges of the six-vertex model as magnetic charges. He formulates the convergence to the compactified free field as the main conjecture on the fluctuations of the model, based on the Coulomb gas representation \cite{Nie}. Theorem~\ref{thm:torus} proves the magnetic part of this picture for \(\sqrt3\le c<2\) and charges \(\pm1\). In our paper \cite{PeiT} we proved the convergence of the height without defects on the torus. For other interacting models there are related results. Park and Wu \cite{PW} obtain the asymptotics of the two-point function of the Villain model at low temperature. The OpenAI preprints \cite{OAI216f,OAI216} treat the spin field in a square, for the Villain and XY models at low temperature \cite[Theorem~1.2]{OAI216f} and for the planar XY model at its critical point, where products are contained in \cite[Proposition~6.4]{OAI216}.

Earlier we treated the height around two defects for \(c\le\sqrt2\) under hypotheses \cite{PeiD}. In \cite{PeiO} we computed the matrix element of \(S^+\) between the two ground states of an odd ring at \(\Delta'=\frac12\), and we deduced \eqref{eq:A} from hypotheses on the torus. Theorem~\ref{thm:torus} and Corollary~\ref{cor:odd} verify the hypotheses that are needed, and Theorem~\ref{thm:plane} replaces the remaining one.

\paragraph{Status of the inputs.} We use the results of \cite{PeiT}. Those results rest on four preprints that have not been refereed, namely \cite{DKLM} (arXiv:2603.06268), \cite{ADHLM} (arXiv:2610.07454), the OpenAI manuscript \cite{OAI225}, and the author's preprint \cite{Pei}. The papers \cite{PeiT} and \cite{PeiO} have not been refereed either. The statements that we use are listed in Section~\ref{ssec:fromI}. We checked the proofs of the statements that we use with AI assistance. No human referee has checked them, or this paper. The theorems above are stated without conditions on this basis.

\paragraph{What is not claimed.} For \(\Delta\ne-\frac12\) we do not prove that \(r^\alpha\beta(r)\) converges. We give no rates of convergence and nothing uniform in \(c\). We say nothing about \(c=2\), that is \(\Delta'=1\), or about \(c<\sqrt3\). Defects at a distance that is small compared with \(R\) are not treated. The second direction of the lattice corresponds to powers of the transfer matrix and not to the time evolution of the chain, so our results contain no correlations of the chain at different imaginary times.

\subsection{Outline of the proof}\label{ssec:outline}

The proof has five steps.

\emph{Many defects} (Sections~\ref{sec:loops} and~\ref{sec:many}). Let \(\Phi(n)\) be the correlation of one source and one sink at distance \(n\) on a torus of sides of order \(n\). We show that the correlation of \(p\) defects at mutual distances at least of order \(n\) is at most \(C\,\Phi(n)^{p/2}\). This uses reflection positivity with respect to horizontal, vertical and diagonal lines. The constant is not one, and this has no effect on the later steps. A simple conservation law shows that \(\Phi(n)\ge an^{-2}\) with some \(a>0\). This gives infinitely many \emph{good} scales at which \(\Phi(m)\le2(n/m)^3\Phi(n)\) for all smaller \(m\).

\emph{One defect} (Section~\ref{sec:one}). On a cylinder with one source, let the height at the two ends be in the lowest states \(v_k\) and \(v_{k-1}\). We subtract the harmonic function with the right circulation from the height. At good scales the difference converges to the stationary free field on the cylinder. The local arguments of \cite{PeiT} apply away from the source. The new point is that no additional harmonic function with a pole at the source can occur.

\emph{The trace} (Section~\ref{sec:trace}). It follows that the operator that inserts a source has a limit, up to unknown constants \(c_k\ge0\), one for each block \(k\). A partition function with \(p\) defects at different heights is the trace of a product of such operators, and we evaluate it.

\emph{The constants} (Section~\ref{sec:equal}). We read the same torus in its two directions. This gives an identity between a function of the vertical separation and a function of the horizontal separation of two defects. So both are constant, and all \(c_k\) are equal. It also follows that all large scales are good. This proves Theorem~\ref{thm:torus}.

\emph{The plane} (Section~\ref{sec:plane}). We compare two tori of different sizes with the same defects. The part of one torus near the defects is exchanged with the same part of the other torus along collars on which the height has bounded oscillation. This shows that the size of the torus is felt only weakly near the defects, and Theorem~\ref{thm:plane} follows. Section~\ref{sec:chain} contains the proofs for the chain and at \(\Delta=-\frac12\).

\section{Preliminaries}\label{sec:prelim}

\subsection{Conventions}\label{ssec:conv}

We use the conventions of \cite{PeiT}. Vertices are the points of \(\Z^2\), or their classes on the torus, and faces are identified with their centres. Distances between lattice objects are in the sup norm, and \(Q_r(x)=x+[-r,r]^2\). The height \(h\) is defined on the faces, up to an additive constant. It has a given parity at each face. Without defects its two periods are \(W=(2k,2m)\) with \(k=\frac N2-\#\text{up}\) and \(m=\#\text{right}-\frac M2\), where \(\#\text{up}\) is the number of up arrows in a row and \(\#\text{right}\) the number of right arrows in a column. For even \(N,M\) the law of the arrows on \(\TT_{N,M}\) without defects is \(\PP=\PP_{N,M}\), its conditional law given \(W=w\) is \(\PP_w\), and \(\Ppl\) is the plane law. The letters \(C,a,b\) stand for positive constants that may change from line to line and depend on \(c\).

The transfer matrix \(T=\bigoplus_kT_k\) is real symmetric with nonnegative entries. The largest eigenvalue \(\Lambda_k\) of \(T_k\) is simple. We put
\begin{equation}\label{eq:UP}
 U=T/\Lambda_0,\qquad P_k=T_k/\Lambda_k .
\end{equation}
A product of transfer matrices is read from the right to the left as going upwards. A source on the vertical edge in column \(0\) between two rows of vertices is the matrix \(I_V=S_0^+\). It maps the block \(k\) to the block \(k-1\), because it adds one up arrow. Let \(I_H\) be the matrix of one row of vertices with a source on the horizontal edge between the columns \(0\) and \(1\), divided by \(\Lambda_0\). It also maps the block \(k\) to the block \(k-1\), because the two halves of the source are two incoming arrows for the row. We put \(h_V=0\) and \(h_H=1\), the number of rows of vertices in \(I_o\), and
\begin{equation}\label{eq:Fok}
 F_{N,o,k}=\langle v_{k-1},I_ov_k\rangle\qquad(o\in\{V,H\},\ k\in\Z),\qquad F_{N,V,0}=F_N .
\end{equation}
Consider the reflection in a horizontal line together with the reversal of all arrows. It preserves the vertical arrows and the weights, exchanges sources and sinks, and exchanges the lower and the upper end. So a sink is given by the transposed matrix \(I_o^{\mathsf T}\).

For a finite set \(S\) of defects on \(\TT_{N,M}\) and a function \(Y\) of the arrow configuration let
\begin{equation}\label{eq:zetaY}
 \zeta_{N,M}(S;Y)=\frac1{Z_{N,M}}\sum_{\text{configurations with the defects }S}(\text{weight})\ Y ,
\end{equation}
so \(\zeta_{N,M}(S;1)=\zeta_{N,M}(S)\). For \(S=\emptyset\) this is \(\EE_{N,M}Y\).

The function \eqref{eq:E} has the following properties.

\begin{lemma}\label{lem:E}
Let \(\sum_i\sigma_i=0\).
\begin{enumerate}
\item[\textup{(a)}] \(\cE_\tau(w,\sigma)\) has the period \(1\) in each \(u_i\) and the period \(\tau\) in each \(y_i\). It is positive and continuous on distinct points.
\item[\textup{(b)}] For \(\epsilon\in\{1,-1\}\) and points with distinct \(y_i\in[0,\tau)\), in increasing order, let \(g_i=y_{i+1}-y_i\) with \(y_{p+1}=y_1+\tau\), \(S_i=\sigma_1+\dots+\sigma_i\), \(s_{ij}=y_j-y_i\) and \(q_n(t)=\ee^{-2\pi nt}\). Then \(\cE_\tau(w,\sigma)=\cE^{+}_\tau(w,\sigma)\), where
\begin{equation}\label{eq:Eosc}
\begin{aligned}
 \cE^{\epsilon}_\tau(w,\sigma)={}&\frac{\sum_{k}\ee^{-\theta\sum_ig_i(k-S_i)^2}}{\sum_k\ee^{-\theta\tau k^2}}\ \frac{\sum_{j}\epsilon^j\ee^{-\pi^2\tau j^2/\theta}\cos2\pi j\mathsf U}{\sum_j\epsilon^j\ee^{-\pi^2\tau j^2/\theta}}\\
 &\times\exp\biggl\{-\alpha\sum_{n\ge1}\frac{p\,q_n(\tau)+\sum_{i<j}\sigma_i\sigma_j\cos(2\pi n(u_i-u_j))\,[q_n(s_{ij})+q_n(\tau-s_{ij})]}{n\,(1-q_n(\tau))}\biggr\}.
\end{aligned}
\end{equation}
\item[\textup{(c)}] The rotation of the plane by \(-\frac\pi2\) and the scaling by \(1/\tau\) map the point \((u,y)\) to \((y/\tau,-u/\tau)\). If \(w'\) is the image of \(w\), then \(\cE_{1/\tau}(w',\sigma)=\tau^{p\alpha/2}\cE_\tau(w,\sigma)\).
\item[\textup{(d)}] For fixed distinct points \(z_i\) of the plane, \(\cE_\tau(tz,\sigma)=(1+o(1))\prod_{i<j}(2\pi t|z_i-z_j|)^{\alpha\sigma_i\sigma_j}\) as \(t\downarrow0\).
\item[\textup{(e)}] If \(y_i=0\) for all \(i\), then \(\cE_\tau(w,\sigma)\to\prod_{i<j}|2\sin\pi(u_i-u_j)|^{\alpha\sigma_i\sigma_j}\) as \(\tau\to\infty\).
\end{enumerate}
\end{lemma}

\begin{proof}
By neutrality \(\sum_{i<j}\sigma_i\sigma_j=-\frac p2\), and for any numbers \(x_i\)
\begin{equation}\label{eq:squares}
 \sum_{i<j}\sigma_i\sigma_j(x_i-x_j)^2=-\Bigl(\sum_i\sigma_ix_i\Bigr)^2 .
\end{equation}

(b) By the product formula for \(\vartheta_1\) and \(\log|1-z|=-\sum_n\operatorname{Re}z^n/n\), for \(0<s<\tau\)
\begin{equation}\label{eq:logtheta}
 \log\left|\frac{2\pi\vartheta_1(u+\ii s|\ii\tau)}{\vartheta_1'(0|\ii\tau)}\right|=\pi s-\sum_{n\ge1}\frac{\cos(2\pi nu)\,[q_n(s)+q_n(\tau-s)]-2q_n(\tau)}{n\,(1-q_n(\tau))} .
\end{equation}
We multiply by \(\alpha\sigma_i\sigma_j\) and sum over \(i<j\). The terms with \(q_n(\tau)\) give \(-\alpha\sum_np\,q_n(\tau)/(n(1-q_n(\tau)))\). So the product in \eqref{eq:E} is the exponential in \eqref{eq:Eosc} times \(\exp(\theta\sum_{i<j}\sigma_i\sigma_js_{ij})\), because \(\pi\alpha=\theta\). Next, \(\sum_ig_i(k-S_i)^2=\tau k^2-2k\sum_ig_iS_i+\sum_ig_iS_i^2\). The function \(f(t)=\sum_i\sigma_i\one\{t>y_i\}\) equals \(S_i\) on the \(i\)-th gap and vanishes for \(t<y_1\) and \(t>y_p\). So \(\sum_ig_iS_i=\int f=-\mathsf Y\) and
\begin{equation*}
 \sum_ig_iS_i^2=\int f^2=-\sum_{i,j}\sigma_i\sigma_j\max(y_i,y_j)=-\sum_{i<j}\sigma_i\sigma_js_{ij} .
\end{equation*}
Hence \(\sum_k\ee^{-\theta\sum_ig_i(k-S_i)^2}=\exp(\theta\sum_{i<j}\sigma_i\sigma_js_{ij})\sum_k\ee^{-\theta(\tau k^2+2k\mathsf Y)}\). It follows that \eqref{eq:E} equals \eqref{eq:Eosc} with \(\epsilon=1\).

(a) The period in \(u_i\) is clear. If \(y_1\) is replaced by \(y_1+\tau\), then \(|\vartheta_1(v+\ii\tau|\ii\tau)|=\ee^{\pi\tau+2\pi\operatorname{Im}v}|\vartheta_1(v|\ii\tau)|\) shows that the product in \eqref{eq:E} gets the factor \(\exp(\theta\sum_{j\ne1}\sigma_1\sigma_j(\tau+2(y_1-y_j)))=\exp(-\theta\tau-2\theta\sigma_1\mathsf Y)\). The substitution \(k\mapsto k-\sigma_1\) shows that the sum over \(k\) gets the inverse factor. The function \(\vartheta_1(\cdot|\ii\tau)\) vanishes only at the points of \(\Z+\ii\tau\Z\). The sum over \(j\) is positive by Poisson summation. This proves (a).

(c) Poisson summation gives
\begin{equation}\label{eq:poisson}
 \sum_{k\in\Z}\ee^{-\theta(\tau k^2+2ky)}=\Bigl(\frac{\pi}{\theta\tau}\Bigr)^{1/2}\ee^{\theta y^2/\tau}\sum_{j\in\Z}\ee^{-\pi^2j^2/(\theta\tau)}\cos(2\pi jy/\tau) .
\end{equation}
So the sum over \(k\) in \(\cE_\tau(w,\sigma)\), with its denominator, is \(\ee^{\theta\mathsf Y^2/\tau}\) times the sum over \(j\) in \(\cE_{1/\tau}(w',\sigma)\) with its denominator. In the same way the sum over \(j\) in \(\cE_\tau(w,\sigma)\) is \(\ee^{-\theta\mathsf U^2/\tau}\) times the sum over \(k\) in \(\cE_{1/\tau}(w',\sigma)\). The modular transformation of \(\vartheta_1\) gives
\begin{equation*}
 \left|\frac{\vartheta_1}{\vartheta_1'(0)}\right|\Bigl(\frac{s-\ii u}\tau\Big|\frac\ii\tau\Bigr)=\frac1\tau\,\ee^{\pi(u^2-s^2)/\tau}\left|\frac{\vartheta_1}{\vartheta_1'(0)}\right|(u+\ii s|\ii\tau) .
\end{equation*}
By \eqref{eq:squares} the product over the pairs gets the factor \(\tau^{p\alpha/2}\exp(\theta(\mathsf Y^2-\mathsf U^2)/\tau)\). The exponentials cancel.

(d) Here \(\mathsf U\) and \(\mathsf Y\) are \(O(t)\), so the two quotients of sums tend to one, and \(\vartheta_1(v|\ii\tau)/\vartheta_1'(0|\ii\tau)=v(1+o(1))\) as \(v\to0\). (e) follows from \(\mathsf Y=0\) and \(\vartheta_1(u|\ii\tau)/\vartheta_1'(0|\ii\tau)\to\pi^{-1}\sin\pi u\).
\end{proof}

\subsection{What is taken from the paper on the torus}\label{ssec:fromI}

We refer to the numbered statements of \cite{PeiT} by their numbers with the letter T. So Theorem~T1 is \cite[Theorem~1]{PeiT}. We use the following.

\begin{description}
\item[\inp{T1}] \emph{Partition function} (Theorem~T1). If \(N\) is even, \(M/N\to\tau\) and \((-1)^M=\epsilon\), then \(\ee^{-fNM}Z_{N,M}\to\eta(\ii\tau)^{-2}\sum_j\epsilon^j\ee^{-\pi^2\tau j^2/\theta}\sum_k\ee^{-\theta\tau k^2}\), where \(f\) is the free energy per vertex and \(\eta\) is Dedekind's function.
\item[\inp{T2}] \emph{Periods and largest eigenvalues} (Theorems~T2, T3 and~T5, Proposition~T7.1). For even \(N,M\) with \(M/N\to\tau\) the law of \((k,m)\) converges to a discrete Gaussian law that gives positive mass to every point of \(\Z^2\). For each fixed \(k\), \(\log\Lambda_k=Nf+(\frac\pi6-\theta k^2)/N+o(1/N)\). The numbers \(\ee^{-fNM}\Tr T_k^M\) converge in \(\ell^1(\Z)\).
\item[\inp{T3}] \emph{Low spectrum} (Theorem~T3). For each \(k\) the numbers \(-N\log(|\lambda|/\Lambda_k)\), over the eigenvalues \(\lambda\ne0\) of \(T_k\), converge with multiplicity to the list \(E_{j,\mathbf n}=\frac{\pi^2j^2}\theta+2\pi\sum_{r\ge1}r(n_r^++n_r^-)\), \(j\in\Z\), \(n_r^\pm\in\Z_{\ge0}\). The eigenvectors that belong to a label \((j,\mathbf n)\) have the sign \((-1)^j\) of \(\lambda\) and the eigenvalue \((-1)^j\ee^{2\pi\ii(jk+\ell)/N}\) of the translation \(R_N\) by one site, with \(\ell=\sum_rr(n_r^+-n_r^-)\).
\item[\inp{T4}] \emph{One vacuum} (Proposition~T6.1). For even \(N\ge N_0\) all eigenvalues of \(T\) other than \(\Lambda_0\) are smaller than \(\Lambda_0\) in absolute value, and \(\|U^l-\Pi_0\|_1\le C\ee^{-bl/N}\) for \(l\ge T_0N+2\), where \(\Pi_0\) is the orthogonal projection on \(v_0\).
\item[\inp{T5}] \emph{Height gap} (Proposition~T3.3, Lemmas~T3.4 and~T3.5). For a box \(Q\) of side \(s\) and \(\eta\in(0,1)\) let \(\cD_\eta(Q)\) be the maximum of \(\min_Ah-\max_Bh\) over all pairs of paths \(A,B\) of adjacent faces in \(Q\) with diameter at least \(\eta s\). There are an absolute \(s_0>0\) and constants with \(\PP(\cD_\eta(Q)\ge t)\le C_\eta\ee^{-a_\eta t}\) for all boxes of side \(s\le s_0\min(N,M)\). The constants do not depend on \(N,M\). The same holds for \(\Ppl\) and all boxes. The \emph{reference height} \(T(Q)\) is the height at the first face of a certain path in \(Q\). This path has diameter at least \(s/4\), and \(h\) differs from \(T(Q)\) by at most two on it.
\item[\inp{T6}] \emph{Collars} (Lemmas~T4.2 and~T4.3, Section~T4.1). See Section~\ref{ssec:collars} below.
\item[\inp{T7}] \emph{Moments} (Lemma~T4.4, Corollary~T4.5, Proposition~T4.6). Under \(\PP_w\) and \(\Ppl\) we have \(\|\int hg\|_q\le C_qs^2\|g\|_\infty\) for bounded \(g\) with \(\int g=0\) and support in a box of side \(s\), if boxes of side \(16s\) are small, that is, of side at most \(s_0\min(N,M)\).
\item[\inp{T8}] \emph{Comparison with the plane} (Proposition~T4.7). Let \(E_N\) be events that are determined by the differences of the heights in boxes \(Q_{R}(x)\), where \(R=R_N\to\infty\) and \(Q_{8R}(x)\) is small. If \(\Ppl(E_N)\to0\), then \(\PP_w(E_N)\to0\).
\item[\inp{T9}] \emph{Local steps of the Gaussian limit} (Proposition~T4.8, Proposition~T5.1 and its proof, Proposition~T9.1). In particular we use the approximate harmonicity \inp H of Section~T2.2, taken from \cite{ADHLM}, and the plane limit \inp P, taken from \cite{OAI225}, with the constant \(\sigma^2=2/\theta\) from Corollary~T4.
\item[\inp{T10}] \emph{Test vectors} (Sections~T9.3 and~T9.4, Lemma~T9.2 and the proof of Theorem~T3). See Section~\ref{ssec:packets}.
\item[\inp{T11}] \emph{Approximate independence} (Proposition~TB.1, the two-sided form of a lemma of \cite{ADHLM}). See Section~\ref{ssec:exchange}.
\item[\inp{T12}] \emph{The chain} (Section~T10.1). The conjugation by \(\prod_{j\text{ odd}}2S^z_j\) turns \(\cH_N\) into an operator that commutes with \(T\), and \(v_k\) is the positive lowest state of this operator with \(\sum_jS^z_j=-k\).
\end{description}

From \cite{PeiO} we use Theorem~1 and Theorem~3(ii) in Section~\ref{sec:chain}.

By \inp{T1} and \inp{T2}, for even \(N\) and \(M/N\to\tau\), \((-1)^M=\epsilon\),
\begin{equation}\label{eq:TrU}
 \Tr U^M=\frac{Z_{N,M}}{\Lambda_0^M}\longrightarrow O(\tau)\sum_{j}\epsilon^j\ee^{-\pi^2\tau j^2/\theta}\sum_k\ee^{-\theta\tau k^2}\in(0,\infty),\qquad O(\tau)=\prod_{n\ge1}(1-q_n(\tau))^{-2}.
\end{equation}
By \inp{T4}, \(\|U\|\le1\) for \(N\ge N_0\). By \inp{T2}, \(\Lambda_0/\Lambda_k\ge1\) and \((\Lambda_0/\Lambda_k)^l\) is bounded for \(l\le CN\) and fixed \(k\).

Several statements above are formulated in \cite{PeiT} for \(\PP_w\). We also need them for \(\PP\).

\begin{lemma}\label{lem:unrestricted}
Let \(M/N\) stay in a compact subset of \((0,\infty)\), \(N,M\) even.
\begin{enumerate}
\item[\textup{(a)}] The collar lemma T4.3, Lemma~T4.4, Corollary~T4.5 and Proposition~T4.6 hold for \(\PP\).
\item[\textup{(b)}] The comparison \inp{T8} holds for \(\PP\) in place of \(\PP_w\).
\end{enumerate}
The constants in Lemma~T4.3 do not depend on the compact subset.
\end{lemma}

\begin{proof}
(a) The proofs in \cite{PeiT} use Proposition~T3.3, Lemma~T3.5 and the conditional laws in finite sets of faces in a small box. Proposition~T3.3 and Lemma~T3.5 are stated for \(\PP\), with constants that do not depend on \(N\) and \(M\). A change of the heights in a finite set of faces in a small box does not change \(W\), so the conditional laws are the same for \(\PP\) and for \(\PP_w\).

(b) By compactness we may assume \(M/N\to\tau\). By \inp{T2} the laws of \(W\) are tight and every value has a limit probability that is positive. So \inp{T8} applies to each \(\PP_w\), and
\begin{equation*}
 \PP(E_N)\le\PP(|W|>B)+\sum_{|w|\le B}\PP(W=w)\,\PP_w(E_N) .
\end{equation*}
Let first \(N\to\infty\) and then \(B\to\infty\).
\end{proof}

We say that a box is \emph{small} if its side is at most \(s_0\min(N,M)\), as in \cite{PeiT}.

\section{Loops and reflections}\label{sec:loops}

\subsection{Loops}\label{ssec:loops}

In this subsection the grid may be any quotient of \(\Z^2\) by a lattice of translations for which every vertex has four distinct edges. At each vertex we pair the four edges in one of three ways. In a \emph{turn} each horizontal edge is paired with a vertical edge, and there are two turns. In the \emph{crossing} the two horizontal edges are paired and the two vertical edges are paired. Each turn gets the weight \(\frac c2\) and the crossing gets the weight \(1-\frac c2\). These weights are positive because \(c<2\). A choice of a pairing at every vertex decomposes the edges into closed loops. Let \(\PP^\circ\) be the law on the pairings with probability proportional to the product of the weights times \(2^{\#\text{loops}}\).

\begin{lemma}\label{lem:loops}
\begin{enumerate}
\item[\textup{(a)}] \(\zeta(S)\le1\) for every \(S\).
\item[\textup{(b)}] Let \(e\ne f\) be edges, and let \(S\) consist of a source at one of them and a sink at the other one. Then \(\zeta(S)=\frac12\PP^\circ(e,f\text{ lie on the same loop})\). If \(s_e,s_f\in\{\pm1\}\) are the directions of the arrows at \(e\) and \(f\) without defects, with respect to fixed directions, then \(|\EE\,s_es_f|\le2\zeta(S)\).
\item[\textup{(c)}] Let \(S'\) arise from the pair \(S\) in \textup{(b)} by moving the defect at \(e\) to an edge \(e'\ne f\) that has a common vertex with \(e\). Then \(\zeta(S)\le5\,\zeta(S')\).
\item[\textup{(d)}] If \(e\) and \(f\) can be joined by a path of \(l\) edges, each having a common vertex with the next one, then \(\zeta(S)\ge a^{l}\) for some \(a>0\) that depends only on \(c\).
\end{enumerate}
\end{lemma}

\begin{proof}
Orient every edge, and call a pairing compatible if each pair at each vertex consists of one incoming and one outgoing arrow. If the horizontal arrows both point to the vertex or both away from it, exactly the two turns are compatible, with total weight \(c\). In the other cases the crossing and one turn are compatible, with total weight \(1\). So the weight of an arrow configuration is the sum of the weights of the compatible pairings. For given pairings the compatible configurations are the orientations of the loops. A split edge on a loop reverses the direction along the loop. So a loop with defects has a compatible orientation only if the charges alternate along it, and then it has exactly one. Therefore
\begin{equation*}
 Z(S)=\sum_{\text{pairings}}(\text{weight})\prod_{\text{loops}}(2,\,1\text{ or }0),
\end{equation*}
where the factor is \(2\) for a loop without defects, \(1\) for a loop with alternating charges and \(0\) otherwise. This gives (a) and the first part of (b). Without defects the loops have independent uniform orientations given the pairing. So the conditional mean of \(s_es_f\) is \(0\) if \(e,f\) lie on different loops and \(\pm1\) if they lie on the same loop. This proves (b).

(c) Write \(e\sim f\) if \(e,f\) lie on the same loop. Consider a pairing with \(e\sim f\) and \(e'\not\sim e\). At a common vertex of \(e\) and \(e'\) the two pairs belong to two different loops. Every other pairing at this vertex joins the two loops to one loop, which contains \(e,e'\) and \(f\). We choose a turn that is different from the present pairing. As \(\frac c2\ge1-\frac c2\), the weight at the vertex does not decrease, and the total weight is at least one half of the previous one. Each new configuration arises from at most two old ones. So \(\PP^\circ(e\sim f,e'\not\sim f)\le4\,\PP^\circ(e'\sim f)\), and \(\PP^\circ(e\sim f)\le5\,\PP^\circ(e'\sim f)\).

(d) Let \(e'\) and \(f\) have a common vertex. If we change the pairing at this vertex to the one that contains the pair \(\{e',f\}\), then the total weight changes at most by a bounded factor, because the number of loops changes by at most one and all three weights are positive. At most three pairings have the same image. So \(\PP^\circ(e'\sim f)\) is bounded below. Then use (c) along the path.
\end{proof}

We call the change from \(e\) to \(e'\) in (c) an \emph{incident move}. A bounded number of incident moves changes the correlation of a pair by a bounded factor.

\subsection{Reflections}\label{ssec:refl}

We cut the torus along lines that pass through centres of faces. A vertical line of this kind cuts \(M\) horizontal edges in their midpoints. Let \(N\) be even, and consider the reflection \(\varrho\) of \(\TT_{N,M}\) in such a line. It also fixes the line at distance \(N/2\), and the two lines cut the torus into two halves. For an arrow configuration \(\omega\) let \(\vartheta\omega\) be the image of \(\omega\) under \(\varrho\) with all arrows reversed. The arrows on the edges that are cut by the two lines do not change. The weights do not change. Sources become sinks and conversely, and the height is pulled back, \(h_{\vartheta\omega}=h_\omega\circ\varrho\) up to a constant. For a set \(S\) of defects let \(\vartheta S\) be the reflected set with reversed charges, and for a function \(Y\) let \(\vartheta Y(\omega)=Y(\vartheta\omega)\). The same applies to horizontal lines if \(M\) is even.

\begin{lemma}\label{lem:refl}
Let \(S_1,S_2\) be sets of defects in the interior of the two halves, and let \(Y_i\ge0\) be a function of the arrows in the half of \(S_i\). Then
\begin{equation}\label{eq:refl}
 \zeta(S_1\cup S_2;Y_1Y_2)^2\le\zeta(S_1\cup\vartheta S_1;Y_1\,\vartheta Y_1)\ \zeta(S_2\cup\vartheta S_2;Y_2\,\vartheta Y_2).
\end{equation}
\end{lemma}

\begin{proof}
Let \(\cK_i(\xi,\xi')\) be the weighted sum over the configurations in the \(i\)-th half with the defects \(S_i\), multiplied by \(Y_i\), with given arrows \(\xi,\xi'\) on the edges cut by the two lines. The left side is \(Z^{-2}(\sum_{\xi,\xi'}\cK_1\cK_2)^2\), and by the inequality of Cauchy and Schwarz it is at most \(Z^{-2}\sum\cK_1^2\sum\cK_2^2\). As \(\vartheta\) preserves the arrows on the cut edges, \(\sum\cK_i^2=Z\,\zeta(S_i\cup\vartheta S_i;Y_i\vartheta Y_i)\).
\end{proof}

We often use the lemma with \(S_2=\emptyset\) and an event \(E\) in the second half:
\begin{equation}\label{eq:refl1}
 \zeta(S_1;\one_E)\le\zeta(S_1\cup\vartheta S_1)^{1/2}\,\PP(E)^{1/2}.
\end{equation}

The same computation applies to strips. Let \(X\) be the matrix of a strip of \(l\) rows of vertices on the ring of width \(N\), with defects \(S\) and a factor \(Y\ge0\), indexed by the vertical arrows at its upper and lower end. Then the reflected strip has the matrix \(X^{\mathsf T}\), and
\begin{equation}\label{eq:HSdouble}
 \|X\|_\HS^2=\Tr X^{\mathsf T}X=Z_{N,2l}\ \zeta_{N,2l}(S\cup\vartheta S;Y\,\vartheta Y).
\end{equation}

\section{Many defects}\label{sec:many}

\subsection{The bound}\label{ssec:bound}

\begin{proposition}\label{prop:many}
There is an integer \(q_0\), depending only on \(c\), with the following property. For \(n\ge2\) let
\begin{equation}\label{eq:Phi}
 \Phi(n)=\zeta_{4q_0n,\,2n}(S),
\end{equation}
where \(S\) consists of a source and a sink on two vertical edges in one column at distance \(n\). For all \(p\ge2\) and \(B\ge1\) there are \(C,n_0<\infty\) and \(\kappa\in(0,1)\) such that, for all even \(w,h\) with \(B^{-1}\le w/h\le B\), for every set \(S\) of \(p\) defects with mutual distances at least \(D\), and for every integer \(n\) with \(n_0\le n\le\kappa\min(D,w,h)\),
\begin{equation}\label{eq:many}
 \zeta_{w,h}(S)\le C\,\Phi(n)^{p/2}.
\end{equation}
\end{proposition}

The torus in \eqref{eq:Phi} has the height \(2n\), so the two defects have the distance \(n\) in both vertical directions. By Lemma~\ref{lem:loops}(d), \(\Phi(n)>0\). The rest of this subsection is the proof. We may assume that \(S\) is neutral.

\paragraph{Partition functions without defects.} For all even \(w,h\)
\begin{equation}\label{eq:Zlower}
 Z_{w,h}\ge\ee^{fwh}.
\end{equation}
Indeed the column matrix \(X\) for the height \(h\) is real symmetric, so \(Z_{2w,h}=\Tr X^{2w}\le(\Tr X^w)^2=Z_{w,h}^2\), and similarly in the other direction. So \((wh)^{-1}\log Z_{w,h}\) does not increase if both sides are doubled. By \inp{T1} its limit under repeated doubling is \(f\). Also by \inp{T1} and compactness, for every \(B\) there is a constant \(C_B\) with
\begin{equation}\label{eq:Zupper}
 Z_{w,h}\le C_B\,\ee^{fwh}\qquad\text{for all large even }w,h\text{ with }B^{-1}\le w/h\le B .
\end{equation}

\paragraph{Reduction to one box.} Let the \(w\times h\) torus be cut by \(2n_1\) vertical and \(2n_2\) horizontal lines through centres of faces into boxes \(B_{ij}\) with \(l_i\) columns and \(l_j'\) rows, such that no defect lies on a line. Let \(\mathsf t(B_{ij})\) be the torus with \(2n_1l_i\) columns and \(2n_2l_j'\) rows that consists of \(2n_1\times2n_2\) copies of \(B_{ij}\) with its defects, alternately reflected as in Section~\ref{ssec:refl}. Then
\begin{equation}\label{eq:chess}
 Z_{w,h}(S)\le\prod_{i,j}Z\bigl(\mathsf t(B_{ij})\bigr)^{1/(4n_1n_2)} .
\end{equation}
To see this, let \(X_i\) be the matrix of the \(i\)-th vertical strip. By H\"older's inequality for Schatten norms \(\Tr X_1\cdots X_{2n_1}\le\prod_i\|X_i\|_{2n_1}\), and \(\|X_i\|_{2n_1}^{2n_1}=\Tr(X_iX_i^{\mathsf T})^{n_1}\) is the partition function of the torus that is tiled by the \(i\)-th strip and its reflections. Apply the same inequality to this torus in the other direction.

If \(l_i=l_j'=\ell\), then
\begin{equation}\label{eq:volume}
 Z\bigl(\mathsf t(B_{ij})\bigr)\le Z\bigl(\mathsf t_0(B_{ij})\bigr)^{n_1n_2},
\end{equation}
where \(\mathsf t_0(B)\) is the torus with \(2\ell\) columns and \(2\ell\) rows that consists of \(2\times2\) reflected copies of \(B\). This follows from \(\Tr Y^n\le(\Tr Y)^n\) for the positive semidefinite matrices \(Y=XX^{\mathsf T}\), used in both directions.

Now let the \(p\) defects have mutual distances larger than \(2\ell\), let \(\min(w,h)\ge8p\ell\), and let \(\ell\) be large. The projections of the defects to the first axis leave an interval of length at least \(8\ell\) on the circle of length \(w\). There is exactly one integer \(n_1\) with \(w=(2n_1-1)\ell+l_*\) and \(\ell\le l_*<3\ell\). We use \(2n_1-1\) strips of width \(\ell\) and one strip of width \(l_*\), and we put the exceptional strip into the interval. Its position can be moved through \(\ell\) consecutive values. So the positions of the lines near the defects are arbitrary modulo \(\ell\). We do the same in the other direction. We choose the lines such that no defect lies on a line. Each box contains at most one defect, because the distances are larger than \(2\ell\). The boxes with a defect have the size \(\ell\times\ell\). For a box without defects the torus \(\mathsf t(B_{ij})\) has between \(w/2\) and \(3w\) columns and between \(h/2\) and \(3h\) rows, and we use \eqref{eq:Zupper}. For a box with a defect we use \eqref{eq:volume}. Finally we divide by \eqref{eq:Zlower}. As the areas of the boxes add up to \(wh\), we obtain
\begin{equation}\label{eq:onebox}
 \zeta_{w,h}(S)\le C_B\prod_{B_{ij}\text{ with a defect}}\Bigl[\ee^{-4f\ell^2}Z\bigl(\mathsf t_0(B_{ij})\bigr)\Bigr]^{1/4}
\end{equation}
for every admissible choice of the lines, where \(C_B\) depends only on \(B\).

\paragraph{The position in the box.} Let a defect have the coordinates \((x,y)=(\xi\ell,\eta\ell)\) relative to the lower left corner of its box, \(\xi,\eta\in(0,1)\). If the lines run through their \(\ell\) possible positions in each direction, then \(\xi\) and \(\eta\) run independently through \(\ell\) equally spaced values. So the conditions
\begin{equation}\label{eq:offset}
 \xi,\eta\in[\kappa_0,1-\kappa_0],\qquad|\xi-\eta|\ge\kappa_0,\qquad|\xi+\eta-1|\ge\kappa_0
\end{equation}
fail for a given defect for a fraction of at most \(C(\kappa_0+1/\ell)\) of the positions, with an absolute \(C\). We take \(\kappa_0=c_*/p\) with a small absolute constant \(c_*\). Then for large \(\ell\) there is a choice of the lines for which \eqref{eq:offset} holds for all defects.

\paragraph{Diagonal layers.} Fix a box \(B\) with a defect, and consider the torus \(\mathsf t_0(B)\) with \(2\ell\) columns and rows. We use coordinates \((x,y)\) with the origin at the corner of \(B\). The vertices have half-integer coordinates. Let \(\mathsf u=x+y\) and \(\mathsf v=x-y\). The vertices have integer \(\mathsf u\), and the midpoints of the edges have \(\mathsf u\in\Z+\frac12\). There are \(2\ell\) vertices with \(\mathsf u=k\), and \(4\ell\) edges with \(\mathsf u=k+\frac12\), which we order by \(\mathsf v\) modulo \(4\ell\). An arrow gets the bit \(1\) if it points in the direction of increasing \(\mathsf u\), and \(0\) otherwise. Let \(\mathsf M_k\) be the matrix that maps the bits at \(k-\frac12\) to those at \(k+\frac12\) through the vertices with \(\mathsf u=k\). A vertex connects its left and its lower edge, at the positions \(\mathsf v\mp\frac12\), with its upper and its right edge, at the same positions \(\mathsf v\mp\frac12\). By the ice rule the number of ones is preserved. In the basis \(00,10,01,11\) the vertex is the matrix
\begin{equation*}
 (1)\oplus\begin{pmatrix}c&1\\1&c\end{pmatrix}\oplus(1).
\end{equation*}
For example the left bit \(1\), the lower bit \(0\), the upper bit \(1\) and the right bit \(0\) mean that both horizontal arrows point to the vertex, and the weight is \(c\). This matrix is positive semidefinite because \(c\ge1\). So each \(\mathsf M_k\) is real symmetric and positive semidefinite, and it depends only on the parity of \(k\). Moreover
\begin{equation*}
 Z\bigl(\mathsf t_0(B)\bigr)=\Tr\bigl(\mathsf{Sh}\,\mathsf M_{2\ell}\cdots\mathsf M_1\bigr)\ \text{ with the four defects inserted,}
\end{equation*}
where \(\mathsf{Sh}\) is the shift of \(\mathsf v\) by \(2\ell\). Reflection in a line \(\mathsf u=k\) followed by the reversal of all arrows preserves the bits. It maps horizontal edges to vertical edges, exchanges sources and sinks, and realizes the transposition.

\paragraph{Splitting.} The four defects of \(\mathsf t_0(B)\) are at \((\pm\xi\ell,\pm\eta\ell)\). So their values of \(\mathsf u/\ell\), modulo \(2\), are \(\pm(\xi+\eta)\) and \(\pm(\xi-\eta)\). By \eqref{eq:offset} their mutual distances on the circle \(\R/2\Z\) are at least \(2\kappa_0\). In each of the four gaps we choose an even \(k_i\) at distance at most \(2\) from the middle, and we write \(\mathsf M_{k_i}=\mathsf M_{k_i}^{1/2}\mathsf M_{k_i}^{1/2}\). The trace becomes \(\Tr(\mathsf{Sh}\,\mathsf B_4\mathsf B_3\mathsf B_2\mathsf B_1)\), where each \(\mathsf B_i\) contains one defect. So
\begin{equation}\label{eq:fourfactors}
 Z\bigl(\mathsf t_0(B)\bigr)\le\prod_{i=1}^4\|\mathsf B_i\|_\HS .
\end{equation}
Let \(h_i\) be the number of layers in \(\mathsf B_i\), where the two half layers at the ends count one half each. It is even, and \(h_1+\dots+h_4=2\ell\).

\paragraph{Shortening.} Let \(\mu=\|\mathsf M_0^{1/2}\mathsf M_1\mathsf M_0^{1/2}\|\). Then \(\mu^{2\ell}\le\Tr(\mathsf M_0\mathsf M_1)^{2\ell}\). This trace is the partition function of the quotient of \(\Z^2\) by the lattice generated by \((2\ell,2\ell)\) and \((2\ell,-2\ell)\), that is, of the torus with \(4\ell\) columns and \(2\ell\) rows whose upper and lower side are glued with a horizontal shift by \(2\ell\). It equals \(\Tr(\mathsf R\,T^{2\ell})\), where \(T\) is the row matrix for the width \(4\ell\) and \(\mathsf R\) is a translation. As \(T\) is symmetric and commutes with \(\mathsf R\), the trace is at most \(\Tr T^{2\ell}=Z_{4\ell,2\ell}\le C\ee^{8f\ell^2}\). So
\begin{equation}\label{eq:mu}
 \mu\le\ee^{4f\ell+C/\ell} .
\end{equation}
Let \(q\ge4/\kappa_0\) be an integer, and let \(\ell=qm\) with a large integer \(m\). Then \(2m\le\frac12\kappa_0\ell\). The defect in \(\mathsf B_i\) has distance at least \(\kappa_0\ell-C\) from both ends. We remove pairs of layers from the ends of \(\mathsf B_i\), as factors \(\mathsf M_0^{1/2}\mathsf M_1\mathsf M_0^{1/2}\), until a product \(\mathsf B_i^*\) with \(2m\) layers is left that contains the defect at distance \(m+O(1)\) from both ends. We remove \(\frac12(h_i-2m)\le\ell\) pairs. So by \eqref{eq:mu}
\begin{equation}\label{eq:shorten}
 \|\mathsf B_i\|_\HS^2\le\mu^{h_i-2m}\|\mathsf B_i^*\|_\HS^2\le C\,\ee^{4f\ell(h_i-2m)}\,\|\mathsf B_i^*\|_\HS^2 .
\end{equation}

\paragraph{The remaining torus.} The number \(\|\mathsf B_i^*\|_\HS^2=\Tr\mathsf B_i^{*\mathsf T}\mathsf B_i^*\) is the partition function of a quotient of \(\Z^2\) with two defects. The lattice is generated by \((2m,2m)\) and \((2\ell,-2\ell)\). The two defects have opposite charges, one is horizontal and the other one is vertical, and their displacement is \((m,m)+O(1)\) up to the lattice. As \(\ell=qm\), the lattice contains exactly the horizontal vectors \((4\ell j,0)\), \(j\in\Z\), and its projection to the second coordinate is \(2m\Z\). So the quotient is the torus with \(4\ell\) columns and \(2m\) rows whose upper and lower side are glued with a horizontal shift by \(2m\). By a bounded number of incident moves we make both defects vertical, at a vertical separation \(a=m+O(1)\) and at some horizontal displacement. By Lemma~\ref{lem:loops}(c) this costs a constant factor. The new partition function is
\begin{equation*}
 \Tr\bigl(\mathsf R\,X_2T^{a}X_1T^{2m-a}\bigr)
\end{equation*}
with a translation \(\mathsf R\), the row matrix \(T\) for the width \(4\ell\), and the matrices \(X_1,X_2\) of the two defects. Let \(a_1=\lfloor a/2\rfloor\), \(a_2=a-a_1\) and \(b_i=m-a_i\). Since \(\mathsf R\) commutes with \(T\), the trace is at most \(\|T^{a_1}X_1T^{b_1}\|_\HS\,\|T^{b_2}X_2T^{a_2}\|_\HS\). By \eqref{eq:HSdouble} the square of each factor is the partition function of the ordinary torus with \(4\ell\) columns and \(2m\) rows, with a source and a sink on vertical edges in one column at the distance \(2a_i=m+O(1)\). By incident moves and \eqref{eq:Zupper}
\begin{equation}\label{eq:Bstar}
 \|\mathsf B_i^*\|_\HS^2\le C_q\,\ee^{8f\ell m}\,\Phi_q(m),\qquad\Phi_q(m)=\zeta_{4qm,\,2m}(S_m),
\end{equation}
where \(S_m\) consists of a source and a sink on vertical edges in one column at distance \(m\). We insert \eqref{eq:Bstar} into \eqref{eq:shorten} and \eqref{eq:fourfactors}. The exponents add up to \(\frac12\sum_i4f\ell h_i=4f\ell^2\). So \(\ee^{-4f\ell^2}Z(\mathsf t_0(B))\le C_q\,\Phi_q(m)^2\), and \eqref{eq:onebox} gives, for \(\ell=qm\),
\begin{equation}\label{eq:manyq}
 \zeta_{w,h}(S)\le C\,\Phi_q(m)^{p/2}\quad\text{if the mutual distances are larger than }2\ell\text{ and }\min(w,h)\ge8p\ell .
\end{equation}
Here \(q=q(p)\) depends only on \(p\), and \(C\) on \(p\), \(B\) and \(c\).

\begin{proof}[Proof of Proposition~\textup{\ref{prop:many}}]
Let \(q_0=q(2)\), so \(\Phi=\Phi_{q_0}\). For \(p=2\) the claim is \eqref{eq:manyq} with \(m=n\) and \(\kappa=1/(16q_0)\). This \(\kappa\) does not depend on \(B\). Now let \(p>2\) and \(q=q(p)\). We apply the case \(p=2\) to the pair in the definition of \(\Phi_q(m)\). There the distance is \(m\), and the torus has \(4qm\) columns and \(2m\) rows. So \(\Phi_q(m)\le C\,\Phi(n)\) for \(n_0\le n\le\kappa m\). Given \(n\), let \(m=\lceil n/\kappa\rceil\). Then \eqref{eq:manyq} gives \eqref{eq:many} if \(\min(D,w,h)\ge8pqm+1\), and this holds if \(n\) is at most a small multiple of \(\min(D,w,h)\).
\end{proof}

\subsection{A lower bound and good scales}\label{ssec:good}

\begin{lemma}\label{lem:lower}
There is \(a>0\) with \(\Phi(n)\ge an^{-2}\) for all large \(n\).
\end{lemma}

\begin{proof}
Let \(m\) be a large integer, and consider the torus with \(N=4q_0m\) columns and \(2m\) rows without defects. For a vertical edge \(e\) let \(s_e=1\) if its arrow points up and \(s_e=-1\) otherwise. In every row the sum of \(s_e\) over the \(N\) vertical edges is \(-2k\), where \(2k\) is the first period of the height. So for two rows \(\mathcal R,\mathcal R'\) of vertical edges at distance \(m\)
\begin{equation*}
 \sum_{e\in\mathcal R}\sum_{f\in\mathcal R'}\EE\,s_es_f=4\,\EE\,k^2\ge4\,\PP(k\ne0).
\end{equation*}
By \inp{T2} the right side has a positive limit as \(m\to\infty\). By Lemma~\ref{lem:loops}(b) the left side is at most \(2N^2\) times the maximal correlation of a source at \(e\in\mathcal R\) and a sink at \(f\in\mathcal R'\). These edges have distance at least \(m\), in both directions around the torus. By Proposition~\ref{prop:many} with \(p=2\) the maximum is at most \(C\,\Phi(n)\) if \(n_0\le n\le\kappa m\). So \(\Phi(n)\ge aN^{-2}\). For given \(n\) take \(m=\lceil n/\kappa\rceil\).
\end{proof}

From now on \(n_0\) is the constant of Proposition~\ref{prop:many} for \(p=2\) and \(B=1\). We call \(n\ge n_0\) \emph{good} if
\begin{equation}\label{eq:good}
 \Phi(m)\le2\Bigl(\frac nm\Bigr)^3\Phi(n)\qquad\text{for all integers }n_0\le m\le n .
\end{equation}
By Lemma~\ref{lem:lower} the function \(G(n)=n^3\Phi(n)\) is unbounded. So there are infinitely many \(n\) with \(G(n)=\max_{n_0\le m\le n}G(m)\). We call them \emph{records}. Records are good.

\begin{lemma}\label{lem:goodbound}
Let \(p\ge2\), and let \(n\to\infty\) through good scales. Let \(N,M\) be even, with \(N/n\) and \(M/n\) in a compact subset of \((0,\infty)\). There is a constant \(C\), depending on \(p\) and on this subset, such that for every fixed \(d\in(0,1)\) and all large \(n\)
\begin{equation}\label{eq:goodbound}
 \zeta_{N,M}(S)\le C\,d^{-3p/2}\,\Phi(n)^{p/2}
\end{equation}
for all sets \(S\) of \(p\) defects with mutual distances at least \(dN\).
\end{lemma}

\begin{proof}
Let \(m=\min(n,\lfloor\kappa\min(dN,M)\rfloor)\). We have \(m\ge a\,d\,n\), so Proposition~\ref{prop:many} applies for large \(n\). By Proposition~\ref{prop:many} and \eqref{eq:good} \(\zeta_{N,M}(S)\le C\,\Phi(m)^{p/2}\le C(2(n/m)^3)^{p/2}\Phi(n)^{p/2}\).
\end{proof}

\section{The height near one defect}\label{sec:one}

\subsection{Setting}\label{ssec:setting}

In this section and the next one \(n\to\infty\) through good scales, and
\begin{equation*}
 \phi=\phi_n=\Phi(n)^{1/2} .
\end{equation*}
All widths \(N\) are even, and \(N/n\) converges to a number in \((0,\infty)\) that may depend on the application. Lengths are divided by \(N\). So the cylinder \((\Z/N\Z)\times\Z\) becomes \(\cC=\R/\Z\times\R\) with the points \(z=x+\ii y\), and \(|z|\) is the sup-norm distance of \(z\) from \(0\).

\begin{lemma}\label{lem:HS}
Let \(0<a_*<a^*\). There is a constant \(C\) such that for \(A/N\to a>0\), \(B/N\to b>0\) with \(a+b\in[a_*,a^*]\), for \(o\in\{V,H\}\) and all large \(n\)
\begin{equation}\label{eq:HS}
 \|U^AI_oU^B\|_\HS\le C\min(a,b)^{-3/2}\,\phi .
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{eq:HSdouble} the square of the left side is \(\Tr U^{L}\,\zeta_{N,L}(S)\) with \(L=2(A+B+h_o)\), where \(S\) consists of a source and a sink in one column at the vertical distances \(2A+h_o\) and \(2B+h_o\). The trace is bounded by \eqref{eq:TrU}. Lemma~\ref{lem:goodbound} with \(p=2\) bounds the correlation.
\end{proof}

We apply this with the vectors \(v_{k-1}\) and \(v_k\). By \eqref{eq:Fok}
\begin{equation}\label{eq:perronentry}
 \langle v_{k-1},U^AI_oU^Bv_k\rangle=\Bigl(\frac{\Lambda_{k-1}}{\Lambda_0}\Bigr)^A\Bigl(\frac{\Lambda_k}{\Lambda_0}\Bigr)^BF_{N,o,k} .
\end{equation}
So \(F_{N,o,k}/\phi\) is bounded for fixed \(k\), and we pass to a subsequence along which
\begin{equation}\label{eq:cok}
 \frac{F_{N,o,k}}\phi\longrightarrow c_{o,k}\in[0,\infty)\qquad\text{for all }o\in\{V,H\},\ k\in\Z .
\end{equation}
At this stage we do not know that these limits are positive. By \inp{T2} the factors in \eqref{eq:perronentry} converge, so \(c_{o,k}\le C_{a,b}\,\ee^{\theta(a(k-1)^2+bk^2)}\). As \(a\) and \(b\) are arbitrary,
\begin{equation}\label{eq:cgrowth}
 \text{for every }\epsilon>0\text{ there is }C_\epsilon\text{ with }c_{o,k}\le C_\epsilon\,\ee^{\epsilon k^2}\text{ for all }k .
\end{equation}

\emph{In the rest of this section \(o\) and \(k\) are fixed and \(c_{o,k}>0\).} On the cylinder consider the configurations with one source of type \(o\), whose midpoint is the origin of \(\cC\), in the block \(k\) below and in the block \(k-1\) above. On a strip that contains the source, we give a configuration the weight of its rows, normalized as in \(P_k\) below, \(P_{k-1}\) above and \(I_o\) at the source, times \(v_k\) at the lower end and \(v_{k-1}\) at the upper end, divided by \(F_{N,o,k}\). By the eigenvalue equations this gives a consistent family of probability laws. We write \(\nu_N\) for the law on the cylinder, and also for its expectation. Let \(\mu_{k,N}\) be the corresponding law without a source, in the block \(k\), with \(v_k\) at both ends. If \(\Lambda\) is a finite set of faces that does not contain a face of the split edge, a change of the heights in \(\Lambda\) does not change the blocks. So the conditional law of the heights in \(\Lambda\) given the other heights is the same as in Section~T4.1.

\subsection{Comparison with the torus without defects}\label{ssec:compare}

\begin{lemma}\label{lem:compare}
There are \(\eta,d_0\in(0,\frac18)\) and \(C<\infty\) such that the following holds. Let \(z\in\cC\setminus\{0\}\) and \(d=\min(d_0,|z|)\), and let \(Y\ge0\) be a function of the differences of the heights in the box with centre \(Nz\) and side \(\eta dN\). For \(n\ge n(d)\)
\begin{equation}\label{eq:compareone}
 \nu_N(Y)\le C\,d^{-3/2}\,\bigl(\EE_{N,N}[Y^4]\bigr)^{1/4},
\end{equation}
where on the right the box is translated into \(\TT_{N,N}\).
\end{lemma}

\begin{proof}
Let \(z=x+\ii y\) with \(x\in(-\frac12,\frac12]\), and let \(\eta\) be small.

\emph{The case \(|y|\ge d/4\).} Let \(y>0\). We cut the cylinder horizontally at the height \(r_1=\lfloor(y-d/8)N\rfloor\), which is between the source and the box. Let \(X_Y\) be the matrix of the \(N/2\) rows above the cut in the block \(k-1\), with the factor \(Y\), divided by \(\Lambda_{k-1}^{N/2}\). Then, up to a bounded change of the number of rows,
\begin{equation*}
 F_{N,o,k}\,\nu_N(Y)=\langle v_{k-1},X_YP_{k-1}^{r_1}I_ov_k\rangle\le\|X_Y\|_\HS\,\|P_{k-1}^{r_1}I_ov_k\| .
\end{equation*}
By \eqref{eq:HSdouble}, \(\|X_Y\|_\HS^2\le\Lambda_{k-1}^{-N}Z_{N,N}\,\EE_{N,N}[Y\vartheta Y]\le C\,\EE_{N,N}[Y^2]\). For the second factor let \(j=\lfloor dN/16\rfloor\) and \(l=N/2-j-h_o\). As \(\|P_{k-1}\|\le1\) and \(P_k^lv_k=v_k\),
\begin{equation*}
 \|P_{k-1}^{r_1}I_ov_k\|\le\|P_{k-1}^jI_oP_k^lv_k\|\le\Bigl(\frac{\Lambda_0}{\Lambda_{k-1}}\Bigr)^j\Bigl(\frac{\Lambda_0}{\Lambda_k}\Bigr)^l\|U^jI_oU^l\|_\HS\le C\,d^{-3/2}\phi
\end{equation*}
by Lemma~\ref{lem:HS}. We divide by \(F_{N,o,k}\ge\frac12c_{o,k}\phi\). For \(y<0\) the proof is the same with the transposed matrices.

\emph{The case \(|y|<d/4\).} Then \(|x|\ge d\). Let \(x>0\). Let \(X\) be the matrix of a strip of \(N/2\) rows that has the source in its middle, with the factor \(Y\), normalized by powers of \(\Lambda_0\). The box lies in this strip. As before \(F_{N,o,k}\nu_N(Y)\le C\|X\|_\HS\), and by \eqref{eq:HSdouble}
\begin{equation*}
 \|X\|_\HS^2\le C\,\zeta_{N,N}(S\cup\vartheta S;Y\,\vartheta Y),
\end{equation*}
where \(S\) is the source, \(\vartheta\) is the reflection in a horizontal line, and \(\vartheta S\) is a sink in the same column at the distance \(N/2+O(1)\). Now we reflect in the vertical lines through \(x_1N\) and \((x_1+\frac12)N\) with \(x_1=\frac d4\), rounded to lines through centres of faces. The box of \(Y\) and its image under \(\vartheta\) lie in the half \((x_1,x_1+\frac12)\), and \(S\cup\vartheta S\) lies in the other half, at distance at least \(\frac d4N-1\) from the lines. By Lemma~\ref{lem:refl}
\begin{equation*}
 \zeta_{N,N}(S\cup\vartheta S;Y\vartheta Y)\le\zeta_{N,N}(S')^{1/2}\,\EE_{N,N}[Y_1Y_2Y_3Y_4]^{1/2},
\end{equation*}
where \(S'\) consists of four defects with mutual distances at least \(\frac d4N\), and \(Y_1,\dots,Y_4\) are the images of \(Y\) under four symmetries of the torus. By Lemma~\ref{lem:goodbound} with \(p=4\) the first factor is at most \((C\,d^{-6}\phi^4)^{1/2}\). By H\"older's inequality the second factor is at most \(\EE_{N,N}[Y^4]^{1/2}\). So \(F_{N,o,k}^2\,\nu_N(Y)^2\le C\,d^{-3}\phi^2\,\EE_{N,N}[Y^4]^{1/2}\).
\end{proof}

\subsection{The stationary field}\label{ssec:stationary}

For \(z=x+\ii y\) and \(z'=x'+\ii y'\) in \(\cC\) let
\begin{equation}\label{eq:Kcyl}
 \cK(z,z')=-\frac1{\pi\theta}\log|2\sin\pi(z-z')|=-\frac{|y-y'|}\theta+\frac1{\pi\theta}\sum_{r\ge1}\frac{\ee^{-2\pi r|y-y'|}}r\cos2\pi r(x-x') .
\end{equation}
The equality follows from the expansion of \(\log|1-\ee^{2\pi\ii(z-z')}|\). We have \(-\Delta\cK(\cdot,z')=\frac2\theta\delta_{z'}\). For functions \(f,g\) let \(\cK(f,g)=\iint\cK(z,z')f(z)g(z')\,\dd z\,\dd z'\). By \eqref{eq:Kcyl}, \(\cK(g,g)\ge0\) if \(\int g=0\).

Let \(\mathsf H\) be the Gaussian field on \(\cC\) with an additional independent uniform constant in \(\R/2\Z\), that is, for real \(f\in C_c^\infty(\cC)\) with \(\int f=\pi q\), \(q\in\Z\),
\begin{equation}\label{eq:Hlaw}
 \EE\,\ee^{\ii\mathsf H(f)}=\one\{q=0\}\,\ee^{-\cK(f,f)/2}.
\end{equation}
In terms of the coordinates in Section~T9.3 this is the following. For \(y\in\R\) let \(\beta(y)\in\R/\Z\) be the mean of \(\frac12\mathsf H\) over \(x\), and for \(r\ge1\) let \(Z_r(y)=\sqrt{8\pi\theta r}\int_0^1\frac12\mathsf H(x+\ii y)\ee^{-2\pi\ii rx}\dd x\). By \eqref{eq:Kcyl} \(\mathsf Y(y)=(\beta(y),Z_1(y),Z_2(y),\dots)\) is the stationary process of Section~T9.3. The coordinates are independent. The first one, \(\beta\), is a Brownian motion on \(\R/\Z\) with variance \(1/(2\theta)\) per unit of time and uniform law. The \(Z_r\) are complex Gaussian processes with \(\EE Z_r(y)Z_r(y')=0\) and \(\EE Z_r(y)\overline{Z_r(y')}=q_r(|y-y'|)\), where \(q_r(t)=\ee^{-2\pi rt}\). Let \(\rho\) be the law of \(\mathsf Y(0)\).

\begin{lemma}\label{lem:stationary}
Let \(f\in C_c^\infty(\cC)\) be real with \(\int f\in\pi\Z\). Under \(\mu_{k,N}\), as \(N\to\infty\), the mean of \(\exp(\ii\int(h-2kx)f)\) converges to \eqref{eq:Hlaw}.
\end{lemma}

\begin{proof}
This is contained in the proof of Lemma~T9.2, and we recall the argument. Let \(X\) be the matrix of a strip of the cylinder with \(lN\) rows that contains the support of \(f\), with a fixed integer \(l\), in the block \(k\), with the factor \(Y=\exp(\ii\int(h-2kx)f)\) and divided by \(\Lambda_k^{lN}\). Let \(\Pi\) be the projection on \(v_k\). Then \(\mu_{k,N}(Y)=\Tr(X\Pi)\) and \(\|X\|\le1\). Let \(\varrho>0\) and let \(j/N\to\varrho\), such that \(M=lN+j\) is even. By (T9.4) the error \(|\Tr(X\Pi)-\Tr(XP_k^j)|\) is in the limit at most \(\mathsf r(\varrho)\), where \(\mathsf r(\varrho)\to0\) as \(\varrho\to\infty\). The trace \(\Tr(XP_k^j)\) is a sum over the configurations on \(\TT_{N,M}\) with first period \(2k\). We describe its limit as \(N\to\infty\) with Theorem~T5 and Proposition~T9.1. Let \(t=l+\varrho\) be the limit of \(M/N\). The sector with the second period \(2m\) has the weight \(\prod_r(1-q_r(t))^{-2}\,g_t(m)\) with \(g_t(v)=(\theta/\pi t)^{1/2}\ee^{-\theta v^2/t}\). In this sector the Fourier modes of \(\frac12h-kx\) are independent of its mean, and they are Gaussian with the covariance
\begin{equation*}
 \EE Z_r(y)\overline{Z_r(y')}=\frac{q_r(|y-y'|)+q_r(t-|y-y'|)}{1-q_r(t)} .
\end{equation*}
The mean is uniform modulo one at a given height, and its increments are those of a Brownian bridge with the displacement \(m\) over the time \(t\). So after the sum over \(m\) the increments of the mean in a time interval of length \(l\) have the density \(\sum_mg_{t-l}(m-v)\) with respect to those of the Brownian motion \(\beta\), where \(v\) is the total increment. As \(\varrho=t-l\to\infty\), this density tends to one uniformly in \(v\) by Poisson summation, and the covariance of the modes tends to the stationary one. So the limit of \(\Tr(XP_k^j)\) tends to the expectation for \(\mathsf H\), and the error \(\mathsf r(\varrho)\) tends to zero.
\end{proof}

\subsection{Local estimates}\label{ssec:localone}

Let
\begin{equation}\label{eq:Wk}
 W_k(z)=2kx+\frac1\pi\arg\bigl(1-\ee^{-2\pi\ii z}\bigr),\qquad z\in\cC\setminus\{0\} .
\end{equation}
This multivalued function is harmonic. It increases by \(2\) along a small counterclockwise circle around \(0\). For \(y<0\) we have \(|\ee^{-2\pi\ii z}|<1\), and its period in \(x\) is \(2k\). For \(y>0\)
\begin{equation}\label{eq:Wabove}
 W_k(z)=2(k-1)x+1+\frac1\pi\arg\bigl(1-\ee^{2\pi\ii z}\bigr)\pmod2,
\end{equation}
and the period is \(2(k-1)\). So \(W_k\) has the same circulation and the same periods as the height under \(\nu_N\), and
\begin{equation*}
 H_N=h-W_k
\end{equation*}
is a function on \(\cC\) without \(0\), defined up to an even constant. Here \(h\) is constant on faces, and near the source we use the branch of \(W_k\) that belongs to the chosen path of faces. For real \(f\in C_c^\infty(\cC\setminus\{0\})\) with \(\int f\in\pi\Z\) the number \(\ee^{\ii H_N(f)}\) is well defined, where \(H_N(f)=\int H_Nf\). If \(\int f=0\), then \(H_N(f)\) is well defined. We call such functions \emph{neutral}.

\begin{lemma}\label{lem:localone}
Under \(\nu_N\) the following holds.
\begin{enumerate}
\item[\textup{(a)}] For \(q<\infty\) there is \(C_q\) such that for \(z\in\cC\setminus\{0\}\), \(d=\min(d_0,|z|)\), every bounded neutral \(g\) supported in a square with centre \(z\) and side \(s\le\eta d/16\), and \(n\ge n(d)\)
\begin{equation}\label{eq:momentsone}
 \|H_N(g)\|_{L^q(\nu_N)}\le C_q\,d^{-3/(2q)}\,s^2\|g\|_\infty .
\end{equation}
For every neutral \(g\in C_c^\infty(\cC\setminus\{0\})\) all moments of \(H_N(g)\) are bounded.
\item[\textup{(b)}] Let \(\varphi\in C_c^\infty(\cC\setminus\{0\})\), and let \(|Y_N|\le1\) be determined by the differences of the heights outside a fixed neighbourhood of the support of \(\varphi\). Then \(\nu_N[H_N(-\Delta\varphi)Y_N]\to0\).
\item[\textup{(c)}] Let \(\varphi,f\in C_c^\infty(\cC\setminus\{0\})\) with \(\int f\in\pi\Z\). Then
\begin{equation}\label{eq:SD}
 \nu_N\bigl[H_N(-\Delta\varphi)\,\ee^{\ii H_N(f)}\bigr]-\ii\,\frac2\theta\int\varphi f\ \ \nu_N\bigl[\ee^{\ii H_N(f)}\bigr]\longrightarrow0 .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Proposition~T4.6 for \(\PP\) (Lemma~\ref{lem:unrestricted}) the norm of \(\int hg\) in \(L^{4q}(\PP_{N,N})\) is at most \(C_qs^2\|g\|_\infty\). If \(s<1/N\), the support of \(g\) meets a bounded number of faces, whose heights differ by a bounded amount, and the same bound follows from \(\int g=0\). Lemma~\ref{lem:compare} with \(Y=|\int hg|^q\) gives the bound for \(\int hg\) under \(\nu_N\). The gradient of \(W_k\) at distance \(|z|\) from \(0\) is at most \(C(1+1/|z|)\). So the oscillation of a branch of \(W_k\) on the support of \(g\) is bounded, and \(W_k\) contributes at most \(Cs^2\|g\|_\infty\). A general neutral \(g\) is a finite sum of such functions. To see this, cover the support and a connected neighbourhood of it by small squares, use a partition of unity, and move the masses along a spanning tree of the cover by smooth bumps in the overlaps.

(b) By a partition of unity we may assume that the support of \(\varphi\) is in a small disc, such that all boxes below lie in one box as in Lemma~\ref{lem:compare} and do not meet the source. We follow the proof of Proposition~T4.8. Let \(R=\varrho N\) with a small \(\varrho>0\), let \(D_Rh(x)\) be the height at the face \(x\) minus its average over the circle of radius \(R\), and let \(\Psi_x\) be the conditional expectation of \(D_Rh(x)\) given the differences of the heights outside the box \(Q_{4R}(x)\). By Section~T4.1, \(\Psi_x\) is the same function \(\Psi\) of the heights on the boundary of the box for \(\Ppl\), for \(\PP_{N,N}\) and for \(\nu_N\). By input \inp H, \(\Psi\to0\) in probability under \(\Ppl\). The event \(\{|\Psi_x|>\lambda\}\) is determined by the differences of the heights in \(Q_{5R}(x)\). So its probability under \(\PP_{N,N}\) tends to zero by Lemma~\ref{lem:unrestricted}(b), and its probability under \(\nu_N\) tends to zero by Lemma~\ref{lem:compare}. By Corollary~T4.5 for \(\PP\) and Lemma~\ref{lem:compare} the second moments of \(\Psi_x\) under \(\nu_N\) are bounded. So \(\nu_N|\Psi_x|\to0\), uniformly in the faces \(x\) near the support of \(\varphi\). 

Let \(\delta=1/N\), and let
\begin{equation*}
 \mathsf S_\varrho=\sum_x\frac{4\delta^2}{\varrho^2}\,\varphi(\delta x)\,D_Rh(x),
\end{equation*}
with the sum over all faces. If \(\varrho\) is small, \(Y_N\) is determined by the differences of the heights outside \(Q_{4R}(x)\) for every \(x\) in this sum. So \(\nu_N[D_Rh(x)Y_N]=\nu_N[\Psi_xY_N]\), and \(\nu_N[\mathsf S_\varrho Y_N]\to0\) for each fixed \(\varrho\). After a shift of the summation variable \(\mathsf S_\varrho=\int h\tilde g\), where \(\tilde g\) is constant on faces, has integral zero, and differs by at most \(C_\varphi\delta\varrho^{-2}\) from
\begin{equation*}
 g_\varrho(z)=\frac4{\varrho^2}\Bigl(\varphi(z)-\frac1{2\pi}\int_0^{2\pi}\varphi\bigl(z-\varrho\ee^{\ii\omega}\bigr)\dd\omega\Bigr),\qquad\|g_\varrho+\Delta\varphi\|_\infty\le C_\varphi\varrho^2 .
\end{equation*}
The functions \(\tilde g+\Delta\varphi\) are supported in one small square and have integral zero. By (a) the norm of \(\int h(-\Delta\varphi)-\mathsf S_\varrho\) in \(L^2(\nu_N)\) is at most \(C_\varphi(\delta\varrho^{-2}+\varrho^2)\). Let first \(N\to\infty\) and then \(\varrho\to0\). This gives \(\nu_N[\int h(-\Delta\varphi)Y_N]\to0\). Finally \(\int W_k\Delta\varphi=0\), because \(W_k\) is harmonic.

(c) We follow the proof of Proposition~T5.1. Let \(\epsilon>0\) be small. Take a partition of unity \((\chi_i)\) near the support of \(\varphi\), where \(\chi_i\) is supported in a disc of radius \(\epsilon\) with centre \(y_i\) and has derivatives of order \(j\) bounded by \(C_j\epsilon^{-j}\), such that each point lies in at most \(C\) of the discs of radius \(4\epsilon\). Let \(\eta_i\) be a smooth cutoff that is \(1\) within distance \(2\epsilon\) of \(y_i\) and \(0\) beyond \(3\epsilon\), let \(\rho_i\le C\epsilon^{-2}\) be a smooth probability density supported between the distances \(3\epsilon\) and \(4\epsilon\), and let
\begin{equation*}
 \varphi_i=\chi_i\varphi,\quad g_i=\eta_if-\Bigl(\int\eta_if\Bigr)\rho_i,\quad A_i=H_N(-\Delta\varphi_i),\quad B_i=H_N(g_i),\quad S_\epsilon=\sum_iA_iB_i .
\end{equation*}
The supports stay in a fixed compact subset of \(\cC\setminus\{0\}\). So by (a) \(\|A_i\|_{L^q(\nu_N)}\le C_q\), \(\|B_i\|_{L^q(\nu_N)}\le C_q\epsilon^2\) and \(\|S_\epsilon\|_{L^2(\nu_N)}\le C\), uniformly in \(i\), \(\epsilon\) and \(N\ge N(\epsilon)\). We claim that
\begin{equation}\label{eq:contactone}
 \lim_{\epsilon\to0}\limsup_{N\to\infty}\nu_N\Bigl|S_\epsilon-\frac2\theta\int\varphi f\Bigr|=0 .
\end{equation}
Divide the indices into finitely many groups \(\mathcal I\), whose number does not depend on \(\epsilon\), such that the discs of a group lie in one box as in Lemma~\ref{lem:compare}. Let \(S^{\mathcal I}\) be the sum over \(\mathcal I\) with \(h\) in place of \(H_N\). By the plane limit \inp P, under \(\Ppl\) the variables \(\int h(-\Delta\varphi_i)\) and \(\int hg_i\), \(i\in\mathcal I\), converge jointly in law to centred Gaussian variables \(A_i^0,B_i^0\) with
\begin{equation*}
 \EE A_i^0B_j^0=\frac2\theta\int\varphi_ig_j,\qquad\EE A_i^0A_j^0=\frac2\theta\int\nabla\varphi_i\cdot\nabla\varphi_j,\qquad|\EE B_i^0B_j^0|\le C\epsilon^4 .
\end{equation*}
As \(g_i=f\) on the support of \(\varphi_i\), \(\EE A_i^0B_i^0=\frac2\theta\int\varphi_if\). By Wick's formula the covariance of \(A_i^0B_i^0\) and \(A_j^0B_j^0\) is \(O(\epsilon^4)\), and it vanishes if the discs of radius \(4\epsilon\) around \(y_i\) and \(y_j\) are disjoint. So the variance of \(\sum_{i\in\mathcal I}A_i^0B_i^0\) is \(O(\epsilon^2)\), and by Chebyshev's inequality for \(\lambda>0\)
\begin{equation*}
 \limsup_{N\to\infty}\Ppl\Bigl(\Bigl|S^{\mathcal I}-\frac2\theta\sum_{i\in\mathcal I}\int\varphi_if\Bigr|\ge\lambda\Bigr)\le C\epsilon^2\lambda^{-2}.
\end{equation*}
Let \(E\) be this event. By Proposition~T4.7, \(\PP_w(E)\le D_J\Ppl(E)+C\ee^{-aJ}\) for every integer \(J\ge2\). So \(\PP_{N,N}(E)\) tends to zero if first \(N\to\infty\), then \(\epsilon\to0\), then \(J\to\infty\), and finally the bound on \(|w|\) in the proof of Lemma~\ref{lem:unrestricted} tends to infinity. By Lemma~\ref{lem:compare}, \(\nu_N(E)\le C\,\PP_{N,N}(E)^{1/4}\). The function \(W_k\) does not change \(A_i\), and it changes \(B_i\) by at most \(C\epsilon^3\), so it changes \(S_\epsilon\) by \(O(\epsilon)\) in \(L^1\). Together with the bound in \(L^2\) this proves \eqref{eq:contactone}.

The function \(f-g_i\) has integral in \(\pi\Z\) and vanishes within distance \(2\epsilon\) of \(y_i\). The set \(\cC\setminus\{0\}\) without a small disc is connected. So \(\ee^{\ii H_N(f-g_i)}\) is determined by the differences of the heights outside the disc of radius \(\frac32\epsilon\) around \(y_i\), because the parity of the height at each face is known. By (b) \(\nu_N[A_i\ee^{\ii H_N(f-g_i)}]\to0\) for each \(\epsilon\) and \(i\). Therefore
\begin{align*}
 \nu_N\bigl[H_N(-\Delta\varphi)\ee^{\ii H_N(f)}\bigr]&=\sum_i\nu_N\bigl[A_i\,\ee^{\ii H_N(f)}(1-\ee^{-\ii B_i})\bigr]+o(1)\\
 &=\ii\,\nu_N\bigl[\ee^{\ii H_N(f)}S_\epsilon\bigr]+O\Bigl(\sum_i\nu_N|A_i|B_i^2\Bigr)+o(1).
\end{align*}
The error term is \(O(\epsilon^{-2}\epsilon^4)\). With \eqref{eq:contactone} the claim follows.
\end{proof}

\subsection{No additional pole}\label{ssec:pole}

\begin{proposition}\label{prop:onedefect}
Let \(c_{o,k}>0\). For every real \(f\in C_c^\infty(\cC\setminus\{0\})\) with \(\int f\in\pi\Z\),
\begin{equation*}
 \nu_N\bigl[\ee^{\ii H_N(f)}\bigr]\longrightarrow\EE\,\ee^{\ii\mathsf H(f)}.
\end{equation*}
\end{proposition}

\begin{proof}
Fix \(f\) with \(\int f=\pi q\), and pass to a subsequence along which \(\nu_N[\ee^{\ii H_N(f)}]\to\chi\) and, for all neutral \(g\in C_c^\infty(\cC\setminus\{0\})\),
\begin{equation}\label{eq:Tg}
 \nu_N\bigl[H_N(g)\ee^{\ii H_N(f)}\bigr]-\ii\,\cK(g,f)\,\nu_N\bigl[\ee^{\ii H_N(f)}\bigr]\longrightarrow\mathsf T(g) .
\end{equation}
This is possible by Lemma~\ref{lem:localone}(a), first for a countable dense set of \(g\) and then for all \(g\). As \(\cK(-\Delta\varphi,f)=\frac2\theta\int\varphi f\), Lemma~\ref{lem:localone}(c) says that \(\mathsf T(-\Delta\varphi)=0\) for \(\varphi\in C^\infty_c(\cC\setminus\{0\})\). We extend \(\mathsf T\) to all test functions by \(g\mapsto\mathsf T(g-(\int g)\psi)\) with a fixed probability density \(\psi\). This is a harmonic distribution on \(\cC\setminus\{0\}\). So there is a harmonic function \(\mathsf t\) on \(\cC\setminus\{0\}\) with \(\mathsf T(g)=\int\mathsf tg\) for all neutral \(g\).

\emph{Near the source.} Let \(|z|\) be small and let \(\psi_z\) be a radial smooth probability density with centre \(z\) and radius \(r=\eta|z|/64\). By the mean value property \(\nabla\mathsf t(z)=-\int\mathsf t\,\nabla\psi_z\). The components of \(\nabla\psi_z\) are neutral and bounded by \(Cr^{-3}\). By \eqref{eq:momentsone} with \(q=3\), and because \(\cK(\cdot,f)\) is smooth near \(0\), \(|\nabla\mathsf t(z)|\le C|z|^{-1/2}r^{-1}\le C|z|^{-3/2}\). So the holomorphic function \(\partial_z\mathsf t\) and the antiholomorphic function \(\bar\partial_z\mathsf t\) have at most simple poles at \(0\). As \(\mathsf t\) is single valued, the two residues are equal, and
\begin{equation}\label{eq:logpole}
 \mathsf t(z)=a_0\log|z|+(\text{a harmonic function near }0),\qquad a_0\in\C .
\end{equation}

\emph{At the two ends.} Let \(\psi\) be a smooth radial probability density with centre \(0\) and radius at most \(\frac18\), and let \(\psi_z=\psi(\cdot-z)\) for \(|y|\ge1\). We claim that
\begin{equation}\label{eq:growth}
 \limsup_{N\to\infty}\nu_N|H_N(\psi_z-\psi_{\pm\ii})|\le C(1+|y|)^{1/2}\qquad(\pm y\ge1).
\end{equation}
Let \(y\ge1\). Let \(Y\ge0\) be a function of the differences of the heights above the row \(j=\lfloor N/2\rfloor\) over the source. Given the arrows \(\xi\) in this row, the law of the heights above it is the same under \(\nu_N\) and under \(\mu_{k-1,N}\). With \(g_Y(\xi)=v_{k-1}(\xi)\,\mu_{k-1,N}[Y\mid\xi]\) we have
\begin{equation*}
 F_{N,o,k}\,\nu_N(Y)=\langle g_Y,P_{k-1}^{j}I_ov_k\rangle\le\|g_Y\|\,\|P_{k-1}^jI_ov_k\|\le C\phi\,\mu_{k-1,N}[Y^2]^{1/2},
\end{equation*}
because \(\|g_Y\|^2=\mu_{k-1,N}[\mu_{k-1,N}[Y\mid\xi]^2]\). The second norm was bounded in the proof of Lemma~\ref{lem:compare}. We use this for \(Y=\min(|H_N(\psi_z-\psi_\ii)|,J)\) with \(J<\infty\). By \eqref{eq:Wabove}, \(H_N(\psi_z-\psi_\ii)\) differs from \(\int(h-2(k-1)x)(\psi_z-\psi_\ii)\) by a bounded number. By Lemma~\ref{lem:stationary} and \eqref{eq:Kcyl} the limit superior of \(\mu_{k-1,N}[Y^2]\) is at most \(2\cK(\psi_z-\psi_\ii,\psi_z-\psi_\ii)+C\le C(1+y)\). The second moments of \(H_N(\psi_z-\psi_\ii)\) under \(\nu_N\) are bounded in \(N\), so we may let \(J\to\infty\) after \(N\to\infty\). This proves \eqref{eq:growth} for \(y\ge1\). For \(y\le-1\) use \(\mu_{k,N}\) in the same way.

\emph{The case \(q=0\).} Then \(\cK(\psi_z-\psi_{\pm\ii},f)\) is bounded for \(|y|\ge1\). By the mean value property, \eqref{eq:Tg} and \eqref{eq:growth}, \(|\mathsf t(z)|\le C(1+|y|)^{1/2}\) for \(|y|\ge1\). The Fourier coefficients \(\mathsf t_r(y)=\int_0^1\mathsf t(x+\ii y)\ee^{-2\pi\ii rx}\dd x\) satisfy \(\mathsf t_r''=(2\pi r)^2\mathsf t_r\) for \(y>0\) and for \(y<0\). So \(\mathsf t_0\) is constant for \(y>0\) and for \(y<0\), and \(\mathsf t_r\) with \(r\ne0\) tends to zero exponentially at both ends. By \eqref{eq:logpole} \(\Delta\mathsf t=2\pi a_0\delta_0\), so the derivative of \(\mathsf t_0\) jumps by \(2\pi a_0\) at \(y=0\). Hence \(a_0=0\). So \(\mathsf t\) is a bounded harmonic function on all of \(\cC\), and it is constant. Therefore \(\mathsf T(g)=0\) for all neutral \(g\).

Let \(g\) be neutral, and use this for \(f=sg\) with \(s\in\R\). Let \(\chi(s)\) be a subsequential limit of \(\nu_N[\ee^{\ii sH_N(g)}]\), as a function of \(s\). As the moments of \(H_N(g)\) are bounded, \(\chi\) is differentiable, and
\begin{equation*}
 \chi'(s)=\lim\ii\,\nu_N\bigl[H_N(g)\ee^{\ii sH_N(g)}\bigr]=-s\,\cK(g,g)\,\chi(s),\qquad\chi(0)=1 .
\end{equation*}
So \(\chi(s)=\exp(-\frac{s^2}2\cK(g,g))\), which proves the claim for neutral functions. Moreover all moments of \(H_N(g)\) converge to those of \(\mathsf H(g)\).

\emph{The case \(q\ne0\).} For small \(s>0\) let \(\psi^{(s)}\) be a radial smooth probability density supported in \(\{s\le|z|_2\le2s\}\), where \(|\cdot|_2\) is the Euclidean norm, and bounded by \(Cs^{-2}\). By the neutral case
\begin{equation*}
 \lim_{N\to\infty}\nu_N\bigl[H_N(\psi^{(s)}-\psi_\ii)^2\bigr]=\cK(\psi^{(s)}-\psi_\ii,\psi^{(s)}-\psi_\ii)\le C(1+|\log s|) .
\end{equation*}
As \(\cK(\psi^{(s)}-\psi_\ii,f)\) is bounded, \(|\int\mathsf t(\psi^{(s)}-\psi_\ii)|\le C(1+|\log s|)^{1/2}\). By \eqref{eq:logpole} the left side is \(|a_0\log s|+O(1)\). So \(a_0=0\), and \(\mathsf t\) is harmonic on all of \(\cC\). Its mean \(\mathsf t_0(y)\) is an affine function on \(\R\). On the other hand, \eqref{eq:Kcyl} gives \(\cK(\psi_z-\psi_{\pm\ii},f)=-\frac{\pi q}\theta|y|+O(1)\) as \(y\to\pm\infty\). By \eqref{eq:Tg}, \eqref{eq:growth} and the mean value property
\begin{equation*}
 \mathsf t_0(y)=\ii\,\chi\,\frac{\pi q}\theta\,|y|+O(|y|^{1/2})\qquad(y\to\pm\infty).
\end{equation*}
An affine function on \(\R\) has the same slope at both ends. So \(\chi=0\).

The limits do not depend on the subsequence.
\end{proof}

\subsection{Matrix elements between test vectors}\label{ssec:packets}

We recall the test vectors of Section~T9.4. Let \(F\) be a bounded continuous function of \(\beta\) and finitely many \(Z_r\), let \(\delta\in(0,1)\), and let \(\rho_\delta\) be a smooth probability density supported in \((0,\delta)\). In the block \(k\) consider a cylinder with \(N\) rows, divided by \(\Lambda_k^N\). Let \(B_F\) be the corresponding matrix with the factor \(F\). The arguments of \(F\) are the averages, with respect to \(\rho_\delta\) in the distance from one end of the cylinder, of the mean of \(\frac12h-kx\) over \(x\) and of its Fourier coefficients, normalized as \(Z_r\). The height is taken to be even at the face at the origin of the row at this end, and the mean is taken modulo one. The test vector is \(b_F=B_Fv_k\), a vector on the arrows at this end. Its entries satisfy
\begin{equation}\label{eq:pointwise}
 |b_F|\le\|F\|_\infty\,v_k .
\end{equation}

For \(r\ge1\) and \(u\in\R/\Z\) let
\begin{equation}\label{eq:kappar}
 \kappa_r(u)=\ii\sqrt{\frac\alpha{2r}}\ \ee^{-2\pi\ii ru} .
\end{equation}

\begin{proposition}\label{prop:element}
Let \(I\) be the matrix of one defect of type \(o\in\{V,H\}\) and charge \(\sigma\), at the horizontal position \(uN+o(N)\). Let \(A/N\to a>0\) and \(B/N\to b>0\), and let the parity of \(L=A+B+h_o\) be constant. Let \(F\) and \(G\) be functions as above, for the test vectors in the blocks \(k\) and \(k-\sigma\). Then
\begin{equation}\label{eq:element}
 \lim_{\delta\to0}\lim_{n\to\infty}\phi^{-1}\langle b_G,P_{k-\sigma}^AI\,P_k^Bb_F\rangle=c_{o,k+(1-\sigma)/2}\ \EE\bigl[\overline{G(\mathsf S^+\mathsf Y(a))}\,F(\mathsf S^-\mathsf Y(-b))\bigr],
\end{equation}
where \(\mathsf Y\) is the stationary process of Section~\textup{\ref{ssec:stationary}}, and
\begin{align*}
 \mathsf S^-(\beta,(Z_r))&=\bigl(\beta,\ (Z_r-\sigma\kappa_r(u)q_r(b))_r\bigr),\\
 \mathsf S^+(\beta,(Z_r))&=\bigl(\beta+\sigma(u+\tfrac12)+\tfrac L2,\ (Z_r+\sigma\kappa_r(u)q_r(a))_r\bigr).
\end{align*}
\end{proposition}

\begin{proof}
Let \(\sigma=1\). If \(c_{o,k}=0\), then by \eqref{eq:pointwise} the left side is at most \(\|F\|_\infty\|G\|_\infty F_{N,o,k}/\phi\to0\). So let \(c_{o,k}>0\). By the definition of the test vectors, and because \(B_G^{*}\) is the cylinder of \(\overline{B_G}\) after reflection in a horizontal line, the scalar product equals \(F_{N,o,k}\,\nu_N[\overline{G(\cdot)}F(\cdot)]\) for a source at the column \(uN+o(N)\). Here \(F\) is evaluated on the averages of the height over the \(\delta N\) rows just below the lower cut, which is \(B\) rows below the source, and \(G\) is evaluated on the averages over the \(\delta N\) rows just above the upper cut.

Choose the additive constant such that the height is even at the face at the origin of the lower cut. For the source at \(u\) the function to be subtracted is \(W_k(z-u)\). Below the source, by \(\arg(1-w)=-\sum_{r\ge1}\operatorname{Im}w^r/r\),
\begin{equation}\label{eq:below}
 \tfrac12h-kx=\tfrac12H_N-ku+\sum_{r\ge1}\frac{q_r(-y)}{2\pi r}\sin2\pi r(x-u) .
\end{equation}
Above the source, by \eqref{eq:Wabove},
\begin{equation}\label{eq:above}
 \tfrac12h-(k-1)x=\tfrac12H_N-(k-1)u+\tfrac12-\sum_{r\ge1}\frac{q_r(y)}{2\pi r}\sin2\pi r(x-u)\pmod1 .
\end{equation}
In \(b_G\) the height is even at the face at the origin of the upper cut. A path of faces in the column of the origin from the lower cut to the upper cut makes \(L\) steps, and each step changes the parity. As the circulation around the source is even, the side on which the path passes the source is irrelevant modulo two. So the height in \(b_G\) is \(h-d'\) with \(d'\equiv L\) modulo \(2\), and this adds \(\frac L2\) to the mean modulo one. The Fourier coefficient of \(\sin2\pi r(x-u)\) at \(\ee^{2\pi\ii rx}\) is \(\ee^{-2\pi\ii ru}/(2\ii)\), and \(\sqrt{8\pi\theta r}/(2\pi r)=2\sqrt{\alpha/(2r)}\). So the sum in \eqref{eq:below} shifts \(Z_r\) by \(-\kappa_r(u)q_r(-y)\), and the sum in \eqref{eq:above} shifts it by \(+\kappa_r(u)q_r(y)\).

The averaged coordinates of \(\frac12H_N\) at both cuts are given by integrals of \(H_N\) against smooth functions with supports away from the source. A product of powers of \(\ee^{2\pi\ii\beta}\) for the two averaged means and of exponentials of linear functions of the averaged \(Z_r\) is \(\ee^{\ii H_N(f)}\) with \(\int f\in\pi\Z\). So by Proposition~\ref{prop:onedefect} these coordinates converge jointly in law to those of \(\mathsf H\). Replacing \(u\) by the position of the column divided by \(N\), or the origin of the coordinates by the centre of a face, changes the integrals by \(o(1)\) in probability, by \eqref{eq:momentsone}. We let \(n\to\infty\) and then \(\delta\to0\). The process \(\mathsf Y\) has continuous paths, in \(\beta\) and finitely many \(Z_r\), and the sums in \eqref{eq:below} and \eqref{eq:above} are smooth functions of \(y\ne0\). The joint law of the two uniform means is invariant under a common translation, so we may drop \(-ku\) in both means. The mean above is then shifted by \(-(k-1)u+\frac12+ku+\frac L2=u+\frac12+\frac L2\) relative to the mean below. This proves the claim for \(\sigma=1\).

Let \(\sigma=-1\). Then \(I\) is the transposed matrix of a source, from the block \(k+1\) to the block \(k\), and the scalar product is the complex conjugate of \(\langle b_F,P_k^BI^{\mathsf T}P_{k+1}^Ab_G\rangle\). We apply the case \(\sigma=1\) with \(G\) below and \(F\) above. The process \(\mathsf Y\) is reversible. So \(Z_r\) is shifted by \(-\kappa_rq_r(a)\) in \(G\) and by \(+\kappa_rq_r(b)\) in \(F\), the mean in \(F\) is shifted by \(u+\frac12+\frac L2\) relative to the mean in \(G\), and the constant is \(c_{o,k+1}\). As \(\frac L2\equiv-\frac L2\) modulo one, this is the claim.
\end{proof}

\section{Partition functions with defects as traces}\label{sec:trace}

We keep the assumptions of Section~\ref{ssec:setting}. Let \(p\ge2\), let \(N,M\to\infty\) with \(N\) even, \(M/N\to\tau\) and \((-1)^M=\epsilon\) constant. For \(\epsilon=\pm1\) let \(\cE^\epsilon_\tau\) be the function in \eqref{eq:Eosc}.

\begin{proposition}\label{prop:trace}
Let \(S\) consist of \(p\) defects with charges \(\sigma_i\) and types \(o_i\), whose midpoints divided by \(N\) converge to points \((u_i,y_i)\) with \(0\le y_1<\dots<y_p<\tau\), and let \(\sum_i\sigma_i=0\). Along a subsequence as in \eqref{eq:cok}
\begin{equation}\label{eq:tracelimit}
 \phi^{-p}\,\zeta_{N,M}(S)\longrightarrow\cE_\tau^\epsilon(w,\sigma)\ \frac{\sum_{k\in\Z}\ee^{-\theta\sum_ig_i(k-S_i)^2}\prod_{i=1}^pc_{o_i,\,k-S_{i-1}+(1-\sigma_i)/2}}{\sum_{k\in\Z}\ee^{-\theta\sum_ig_i(k-S_i)^2}},
\end{equation}
with \(g_i\) and \(S_i\) as in Lemma~\textup{\ref{lem:E}(b)} and \(S_0=0\).
\end{proposition}

\subsection{Reduction to finite matrices}\label{ssec:finite}

We first choose good bases. Let \(\Phi_{\mathbf l}\), \(\mathbf l=(j,\mathbf n)\), be the orthonormal basis (T9.8) of \(L^2(\rho)\). It consists of the products of \(\ee^{2\pi\ii j\beta}\) and polynomials in finitely many \(Z_r\).

\begin{lemma}\label{lem:basis}
For every \(k\in\Z\) and every label \(\mathbf l\) there are vectors \(e_{\mathbf l}=e_{\mathbf l}^N(k)\) in the block \(k\) with the following properties.
\begin{enumerate}
\item[\textup{(a)}] For every \(D>0\) that is not a value of the list in \inp{T3} and all large \(N\), the vectors \(e_{\mathbf l}\) with \(E_{\mathbf l}<D\) are an orthonormal basis of the span of the eigenvectors of \(T_k\) with \(-N\log(|\lambda|/\Lambda_k)<D\).
\item[\textup{(b)}] For every \(\epsilon'>0\) there are a bounded continuous function \(F\) of \(\beta\) and finitely many \(Z_r\) with \(\|F-\Phi_{\mathbf l}\|_{L^2(\rho)}\le\epsilon'\) and a \(\delta_0>0\), such that \(\limsup_N\|e_{\mathbf l}-b_F\|\le\epsilon'\) for the test vectors \(b_F\) with \(\delta\le\delta_0\).
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(E\) be a value of the list and let \(\mathbf l_1,\dots,\mathbf l_m\) be the labels with \(E_{\mathbf l_i}=E\). In the proof of Theorem~T3 the following was shown for \(\varepsilon>0\). There are bounded continuous \(F_i\) with \(\|F_i-\Phi_{\mathbf l_i}\|\le\varepsilon\) and vectors \(b_i'\) in the span \(V_E\) of the eigenvectors with energies near \(E\), such that \(\|b_i'-b_{F_i}\|\le C\sqrt\varepsilon\) if \(\delta\) is small and \(N\) is large. By Lemma~T9.2 with \(l=a=0\) the scalar products of test vectors satisfy \(\langle b_F,b_G\rangle\to\langle F,G\rangle_{L^2(\rho)}\) if first \(N\to\infty\) and then \(\delta\to0\). The proof is the same if \(b_F\) and \(b_G\) are formed with two different values of \(\delta\) that tend to zero. So the Gram matrix of \(b_1',\dots,b_m'\) is close to the identity, and \(\dim V_E=m\) for large \(N\).

We use this for \(\varepsilon=1/\mathsf n\), \(\mathsf n=1,2,\dots\), and denote the corresponding functions, parameters and vectors by \(F_i^{(\mathsf n)}\), \(\delta_{\mathsf n}\), \(b_i^{(\mathsf n)}\) and \(b_i'^{(\mathsf n)}\). As \(\|F_i^{(\mathsf n)}-F_i^{(\mathsf n')}\|\le\frac1{\mathsf n}+\frac1{\mathsf n'}\), we can choose \(\delta_{\mathsf n}\) small and then \(N_{\mathsf n}\) increasing such that \(\|b_i^{(\mathsf n)}-b_i^{(\mathsf n')}\|\le\frac2{\mathsf n}+\frac2{\mathsf n'}\) for \(\mathsf n'\le \mathsf n\) and \(N\ge N_{\mathsf n}\). Here \(\delta_{\mathsf n}\) can be chosen without regard to the later functions. Indeed, by (T9.10) the scalar product \(\langle b_i^{(\mathsf n')},b_i^{(\mathsf n)}\rangle\) converges to \(\EE[\overline{F_i^{(\mathsf n')}(\mathsf Y^-)}F_i^{(\mathsf n)}(\mathsf Y^+)]\), where \(\mathsf Y^-\) and \(\mathsf Y^+\) are averages of \(\mathsf Y\) over times in \((-\delta_{\mathsf n'},0)\) and \((0,\delta_{\mathsf n})\). By the inequality of Cauchy and Schwarz it differs from \(\langle F_i^{(\mathsf n')},F_i^{(\mathsf n)}\rangle_{L^2(\rho)}\) by at most \(C\) times the sum of the norms of \(F_i^{(\mathsf n')}(\mathsf Y^-)-F_i^{(\mathsf n')}(\mathsf Y(0))\) and \(F_i^{(\mathsf n)}(\mathsf Y^+)-F_i^{(\mathsf n)}(\mathsf Y(0))\). Each of these norms depends on one of the two functions only, and it is small if the corresponding \(\delta\) is small. For \(N_{\mathsf n}\le N<N_{\mathsf n+1}\) let \(e_{\mathbf l_1},\dots,e_{\mathbf l_m}\) be the orthonormalization of the vectors \(b_1'^{(\mathsf n)},\dots,b_m'^{(\mathsf n)}\) with the inverse square root of their Gram matrix. Then \(\limsup_N\|e_{\mathbf l_i}-b_i^{(\mathsf n')}\|\le C{\mathsf n'}^{-1/2}\) for each \(\mathsf n'\). By the convergence of the scalar products, a change of \(\delta\) below a small \(\delta_0\) changes the limit superior by at most \(1/\mathsf n'\). This gives (b). The spaces \(V_E\) for different \(E\) are orthogonal, and (a) follows from \inp{T3}.
\end{proof}

We cut the torus at the middle of each gap between consecutive defects. So there are integers \(A_i,B_i\) with \(A_i/N\to a_i>0\), \(B_i/N\to b_i>0\), \(a_i+b_{i+1}=g_i\) (cyclically) and \(\sum_i(A_i+B_i+h_{o_i})=M\), and
\begin{equation*}
 \phi^{-p}\,\zeta_{N,M}(S)\Tr U^M=\Tr(L_p\cdots L_2L_1),\qquad L_i=\phi^{-1}U^{A_i}I_iU^{B_i},
\end{equation*}
where \(I_i\) is the matrix of the \(i\)-th defect. We may assume that the parities of all \(A_i,B_i\) are constant. By Lemma~\ref{lem:HS}, applied to translates and transposed matrices, \(\|L_i\|_\HS\le C\).

For \(D>0\) let \(\Pi_D\) be the orthogonal projection on the span of the eigenvectors of \(U\) with eigenvalues of absolute value at least \(\ee^{-D/N}\). Then \(\|(1-\Pi_D)U^l\|\le\ee^{-Dl/N}\). We write \(L_i=U^lL_i'U^l\) with \(l/N\to s>0\), where \(2s\) is smaller than all \(a_i,b_i\). By Lemma~\ref{lem:HS} also \(\|L_i'\|_\HS\le C\). So
\begin{equation}\label{eq:cutoff}
 \|L_i-\Pi_DL_i\Pi_D\|_\HS\le C\ee^{-sD/2}
\end{equation}
for large \(N\). As \(p\ge2\), it follows that \(\Tr(L_p\cdots L_1)\) differs from the same trace with \(\Pi_DL_i\Pi_D\) in place of \(L_i\) by at most \(C\ee^{-sD/2}\). The rank of \(\Pi_D\) is bounded as \(N\to\infty\). Indeed \(\Tr U^{M'}\) is bounded for even \(M'\) with \(M'/N\to1\), and each eigenvalue in the range contributes at least \(\ee^{-2D}\) to it. For \(|k|\) larger than a constant that depends on \(D\), the block \(k\) does not contribute to \(\Pi_D\), because \(\ee^{-fNM'}\Tr T_k^{M'}\) converges in \(\ell^1(\Z)\). By \inp{T2}, \inp{T3} and Lemma~\ref{lem:basis}, for all but countably many \(D\), the range of \(\Pi_D\) is spanned, for large \(N\), by the vectors \(e_{\mathbf l}^N(k)\) with \(\theta k^2+E_{\mathbf l}<D\).

So it is enough to find the limits of the matrix elements \(\langle e_{\mathbf l'}(k-\sigma_i),L_ie_{\mathbf l}(k)\rangle\). For bounded continuous \(F,G\) in finitely many coordinates, Proposition~\ref{prop:element} and \inp{T2} give
\begin{equation}\label{eq:formlimit}
 \lim_{\delta\to0}\lim_{n\to\infty}\langle b_G,L_ib_F\rangle=\ee^{-\theta(b_ik^2+a_i(k-\sigma_i)^2)}\,c_{o_i,k+(1-\sigma_i)/2}\ \cJ_i(G,F),
\end{equation}
where \(\cJ_i(G,F)\) is the expectation on the right side of \eqref{eq:element}. Let \(\cL_i\) be the operator on \(L^2(\rho)\) with \(\langle G,\cL_iF\rangle=\cJ_i(G,F)\). It is a Hilbert--Schmidt operator, because the joint law of the pair \((\mathsf S^-\mathsf Y(-b),\mathsf S^+\mathsf Y(a))\) has a square integrable density with respect to \(\rho\otimes\rho\). Indeed the coordinates are independent. For the mean the integral of the square of the density is \(\sum_j\ee^{-2\pi^2j^2(a+b)/\theta}\). For the mode \(r\) the pair is Gaussian with the correlation \(q_r(a+b)\) and the means \(-\sigma\kappa_rq_r(b)\) and \(\sigma\kappa_rq_r(a)\). A Gaussian integral and \(|\kappa_r|^2=\alpha/(2r)\) give
\begin{equation}\label{eq:HSnorm}
 \|\cL_i\|_\HS^2=\sum_{j\in\Z}\ee^{-2\pi^2j^2(a+b)/\theta}\prod_{r\ge1}\frac1{(1-q_r(2a+2b))^2}\exp\Bigl(\frac\alpha r\,\frac{q_r(2a)+q_r(2b)-2q_r(2a+2b)}{1-q_r(2a+2b)}\Bigr)<\infty .
\end{equation} By Lemma~\ref{lem:basis}(b) and the bound on \(\|L_i\|\), the numbers \(\langle e_{\mathbf l'}(k-\sigma_i),L_ie_{\mathbf l}(k)\rangle\) converge to the right side of \eqref{eq:formlimit} with \(G=\Phi_{\mathbf l'}\) and \(F=\Phi_{\mathbf l}\). Let first \(n\to\infty\) and then \(D\to\infty\). On the direct sum of copies of \(L^2(\rho)\) over \(k\in\Z\) the limiting operators are Hilbert--Schmidt operators by Fatou's lemma. We obtain
\begin{equation}\label{eq:traceproduct}
 \lim\,\Tr(L_p\cdots L_1)=\Tr_{L^2(\rho)}(\cL_p\cdots\cL_1)\,\sum_{k\in\Z}\prod_{i=1}^p\ee^{-\theta(b_i(k-S_{i-1})^2+a_i(k-S_i)^2)}\,c_{o_i,k-S_{i-1}+(1-\sigma_i)/2} .
\end{equation}
Here we used that \(\cL_i\) does not depend on \(k\). In the \(k\)-th term the \(i\)-th defect acts from the block \(k-S_{i-1}\) to the block \(k-S_i\). The product of the exponentials is \(\exp(-\theta\sum_ig_i(k-S_i)^2)\).

\subsection{Evaluation}\label{ssec:evaluation}

It remains to compute the trace of \(\cL_p\cdots\cL_1\). The coordinates \(\beta,Z_1,Z_2,\dots\) are independent, and each \(\cL_i\) acts on each of them separately.

\emph{The mean.} On \(\ee^{2\pi\ii j\beta}\) the operator \(\cL_i\) acts as the factor \(\ee^{-\pi^2j^2(a_i+b_i)/\theta}\ee^{-2\pi\ii j(\sigma_i(u_i+1/2)+L_i/2)}\), \(L_i=A_i+B_i+h_{o_i}\). Indeed \(\EE\,\ee^{2\pi\ii j(\beta(-b)-\beta(a))}=\ee^{-\pi^2j^2(a+b)/\theta}\). As \(\sum\sigma_i=0\), \(\sum_i(a_i+b_i)=\tau\) and \(\sum_iL_i=M\), the trace over the mean is
\begin{equation}\label{eq:meantrace}
 \sum_{j\in\Z}\epsilon^j\,\ee^{-\pi^2\tau j^2/\theta}\cos2\pi j\mathsf U .
\end{equation}

\emph{One mode.} Fix \(r\), and write \(q(t)=q_r(t)\), \(\kappa=\sigma_i\kappa_r(u_i)\), \(a=a_i\), \(b=b_i\). For \(\alpha_1,\alpha_2\in\C\) let
\begin{equation*}
 \mathsf e_{\alpha_1,\alpha_2}(Z)=\exp(\alpha_1Z+\alpha_2\bar Z-\alpha_1\alpha_2)=\sum_{m,m'\ge0}\frac{\alpha_1^m\alpha_2^{m'}}{\sqrt{m!\,m'!}}\,\mathsf H_{m,m'}(Z),
\end{equation*}
where the \(\mathsf H_{m,m'}\) are the orthonormal polynomials of Section~T9.3. We claim that
\begin{equation}\label{eq:Lexp}
 \cL_i\,\mathsf e_{\alpha_1,\alpha_2}=\exp\bigl(-q(b)(\alpha_1\kappa+\alpha_2\bar\kappa)\bigr)\ \mathsf e_{q(a+b)\alpha_1+q(a)\bar\kappa,\ q(a+b)\alpha_2+q(a)\kappa} .
\end{equation}
The conditional expectation of \(\mathsf e_{\alpha_1,\alpha_2}(Z(-b)-q(b)\kappa)\) given \(Z(a)=z\) is \(\exp(-q(b)(\alpha_1\kappa+\alpha_2\bar\kappa))\,\mathsf e_{q\alpha_1,q\alpha_2}(z)\) with \(q=q(a+b)\). If \(z\) is a standard complex Gaussian variable, then for a bounded function \(G\) and \(\kappa'=q(a)\kappa\)
\begin{equation*}
 \EE\bigl[\overline{G(z+\kappa')}\,\mathsf e_{q\alpha_1,q\alpha_2}(z)\bigr]=\EE\bigl[\overline{G(z)}\,\mathsf e_{q\alpha_1,q\alpha_2}(z-\kappa')\,\ee^{\bar\kappa'z+\kappa'\bar z-|\kappa'|^2}\bigr],
\end{equation*}
and the product of the last two factors is \(\mathsf e_{q\alpha_1+\bar\kappa',q\alpha_2+\kappa'}(z)\). This proves \eqref{eq:Lexp}.

Let \(t_i\) be the time from the first cut to the \(i\)-th defect, so \(0<t_1<\dots<t_p<\tau\), and let \(\kappa_i=\sigma_i\kappa_r(u_i)\). Composing \eqref{eq:Lexp} for \(i=1,\dots,p\) we get
\begin{equation*}
 \cL_p\cdots\cL_1\,\mathsf e_{\alpha_1,\alpha_2}=\exp(\mathsf C+\mathsf P\alpha_1+\bar{\mathsf P}\alpha_2)\ \mathsf e_{q(\tau)\alpha_1+\mathsf R,\ q(\tau)\alpha_2+\bar{\mathsf R}},
\end{equation*}
\begin{equation*}
 \mathsf P=-\sum_iq(t_i)\kappa_i,\qquad\mathsf R=\sum_iq(\tau-t_i)\bar\kappa_i,\qquad\mathsf C=-2\sum_{i<j}q(t_j-t_i)\operatorname{Re}(\kappa_i\bar\kappa_j).
\end{equation*}
The diagonal matrix element at \(\mathsf H_{m,m'}\) is the coefficient of \(\alpha_1^m\alpha_2^{m'}\) in \(\ee^{\mathsf C+\mathsf P\alpha_1+\bar{\mathsf P}\alpha_2}(q(\tau)\alpha_1+\mathsf R)^m(q(\tau)\alpha_2+\bar{\mathsf R})^{m'}\). For \(|q|<1\)
\begin{equation*}
 \sum_{m\ge0}[\alpha_1^m]\,\ee^{\mathsf P\alpha_1}(q\alpha_1+\mathsf R)^m=\sum_{l\ge0}\frac{(\mathsf P\mathsf R)^l}{l!}\sum_{m\ge l}\binom mlq^{m-l}=\frac1{1-q}\exp\frac{\mathsf P\mathsf R}{1-q} .
\end{equation*}
So the trace over the mode \(r\) is
\begin{equation}\label{eq:modetrace}
 (1-q(\tau))^{-2}\exp\Bigl(\mathsf C+\frac{2\operatorname{Re}\mathsf P\mathsf R}{1-q(\tau)}\Bigr).
\end{equation}
We have \(2|\kappa_i|^2=\frac\alpha r\) and \(2\operatorname{Re}(\kappa_i\bar\kappa_j)=\frac\alpha r\sigma_i\sigma_j\cos2\pi r(u_i-u_j)\). With \(s_{ij}=t_j-t_i\) for \(i<j\),
\begin{equation*}
 2\operatorname{Re}\mathsf P\mathsf R=-\frac\alpha r\Bigl[p\,q(\tau)+\sum_{i<j}\sigma_i\sigma_j\cos(2\pi r(u_i-u_j))\bigl(q(\tau-s_{ij})+q(\tau)q(s_{ij})\bigr)\Bigr].
\end{equation*}
So the exponent in \eqref{eq:modetrace} is the term with \(n=r\) in the exponent of \eqref{eq:Eosc}.

\emph{All modes.} The formula \eqref{eq:Lexp} holds for all modes together, with sequences \((\alpha_{1,r},\alpha_{2,r})_r\) that are square summable, because the sequences \((q_r(a)\kappa_r)_r\) and \((q_r(b)\kappa_r)_r\) are square summable. By \eqref{eq:HSnorm} the product of \(p\ge2\) of these operators has a trace. Let \(\Phi_{\mathbf l}\) depend only on the modes \(r\le J\). Then the matrix element of \(\cL_p\cdots\cL_1\) at \(\Phi_{\mathbf l}\) is the product of the matrix elements for the mean and for the modes \(r\le J\), and of the factors \(\exp(\mathsf C_r)\) for \(r>J\). As \(\sum_r|\mathsf C_r|<\infty\), the last product tends to one as \(J\to\infty\). The trace is the absolutely convergent sum of the diagonal elements. So it is the product of \eqref{eq:meantrace} and of \eqref{eq:modetrace} over all \(r\).

\begin{proof}[Proof of Proposition~\textup{\ref{prop:trace}}]
By the evaluation, the trace on the right side of \eqref{eq:traceproduct} is the product of \eqref{eq:meantrace}, of \(O(\tau)=\prod_r(1-q_r(\tau))^{-2}\), and of the exponential in \eqref{eq:Eosc}. The sum on the right side of \eqref{eq:traceproduct} is the numerator in \eqref{eq:tracelimit}. We divide by the limit \eqref{eq:TrU} of \(\Tr U^M\). The result does not depend on the parities of \(A_i\) and \(B_i\).
\end{proof}

\section{Equality of the constants and the torus theorem}\label{sec:equal}

\subsection{Two readings of one torus}\label{ssec:tworeadings}

For \(o\in\{V,H\}\) we now show that \(c_{o,k}\) does not depend on \(k\).

Let \(n\to\infty\) through good scales, let \(N,M\) be even with \(N/n\) and \(M/n\) convergent in \((0,\infty)\), and let \(\tau=\lim M/N\). We pass to a common subsequence along which the limits \eqref{eq:cok} exist for the width \(N\), denoted by \(c_{o,k}\), and for the width \(M\), denoted by \(c'_{o,k}\). Consider a source and a sink on vertical edges of \(\TT_{N,M}\), with the scaled displacement \((u,s)\) of the sink from the source, \(0<u<1\) and \(0<s<\tau\). Here \(p=2\), \(S_1=1\), \(S_2=0\), and both constants in \eqref{eq:tracelimit} are \(c_{V,k}\). So with
\begin{equation}\label{eq:aofs}
 a(s)=\frac{\sum_kc_{V,k}^2\,\ee^{-\theta\tau k^2+2\theta sk}}{\sum_k\ee^{-\theta\tau k^2+2\theta sk}}\qquad\text{we get}\qquad\phi^{-2}\zeta_{N,M}(S)\longrightarrow a(s)\,\cE_\tau(u,s),
\end{equation}
where \(\cE_\tau(u,s)\) is \(\cE_\tau\) for a source at \(0\) and a sink at \((u,s)\). Now we rotate the torus by \(-\frac\pi2\). It becomes \(\TT_{M,N}\), the defects are on horizontal edges, and the displacement of the sink from the source, divided by the width \(M\), is \((s/\tau,-u/\tau)\). We apply \eqref{eq:tracelimit} for the width \(M\). The constant depends only on the vertical separation, and hence on \(u\). So there is a function \(a'(u)\), formed with \(c'_{H,k}\) as in \eqref{eq:aofs}, such that the same limit is \(a'(u)\,\cE_{1/\tau}(s/\tau,-u/\tau)\). By Lemma~\ref{lem:E}(c) with \(p=2\) this is \(a'(u)\,\tau^\alpha\,\cE_\tau(u,s)\). As \(\cE_\tau>0\),
\begin{equation*}
 a(s)=\tau^\alpha a'(u)\qquad(0<u<1,\ 0<s<\tau).
\end{equation*}
So both sides are constant. Let \(\bar a\) be the value of \(a(s)\). With \(x=\ee^{2\theta s}\),
\begin{equation*}
 \sum_{k\in\Z}(c_{V,k}^2-\bar a)\,\ee^{-\theta\tau k^2}x^k=0\qquad(1<x<\ee^{2\theta\tau}).
\end{equation*}
By \eqref{eq:cgrowth} this Laurent series converges for all \(x\ne0\), so all its coefficients vanish. Hence \(c_{V,k}^2=\bar a\) for all \(k\). In the same way \(c'^2_{H,k}=\tau^{-\alpha}\bar a\) for all \(k\). For \(M=N\) this gives \(c_{H,k}^2=c_{V,k}^2\) at the same width. Applying this at the width \(M\) we also get \(c'^2_{V,k}=\tau^{-\alpha}\bar a\). We have shown: \emph{along the subsequence}
\begin{equation}\label{eq:equal}
 c_{V,k}^2=c_{H,k}^2=\bar a(N)\quad\text{for all }k,\qquad\bar a(M)=\tau^{-\alpha}\,\bar a(N).
\end{equation}

\emph{The value.} Take \(N=4q_0n\) and the height \(2n\). The pair in the definition \eqref{eq:Phi} has \(\phi^{-2}\zeta=1\), and its scaled displacement is \((0,\frac1{4q_0})\) at the aspect ratio \(\frac1{2q_0}\). By \eqref{eq:tracelimit} and \eqref{eq:equal} \(1=\bar a(4q_0n)\,e_0\) with \(e_0=\cE_{1/(2q_0)}(0,\frac1{4q_0})\in(0,\infty)\). So for all \(o\) and \(k\), if \(N/(4q_0n)\to x\in(0,\infty)\), then
\begin{equation}\label{eq:Fvalue}
 \frac{F_{N,o,k}^2}{\Phi(n)}\longrightarrow\frac{x^{-\alpha}}{e_0} .
\end{equation}
The limit does not depend on the subsequence. So \eqref{eq:Fvalue} holds along all good scales \(n\to\infty\).

\subsection{All large scales are good}\label{ssec:allgood}

\begin{lemma}\label{lem:allgood}
All sufficiently large integers are good. As \(n\to\infty\), \(\Phi(\lfloor\lambda n\rfloor)/\Phi(n)\to\lambda^{-\alpha}\) uniformly for \(\lambda\) in compact subsets of \((0,\infty)\). For even \(N\to\infty\), \(o\in\{V,H\}\) and fixed \(k\), \(F_{N,o,k}/F_N\to1\). For every \(p\) and every compact set of aspect ratios there is \(C\) such that, for all \(d\in(0,1)\) and \(N\ge N(d)\),
\begin{equation}\label{eq:Fbound}
 \zeta_{N,M}(S)\le C\,d^{-3p/2}\,F_N^p
\end{equation}
for all sets \(S\) of \(p\) defects with mutual distances at least \(dN\).
\end{lemma}

\begin{proof}
Let \(n\to\infty\) through good scales and let \(n'/n\to\lambda\in(0,\infty)\). We apply \eqref{eq:tracelimit}, \eqref{eq:equal} and \eqref{eq:Fvalue} at the width \(4q_0n'\) to the pair that defines \(\Phi(n')\). This gives \(\Phi(n')/\Phi(n)\to(\lambda^{-\alpha}/e_0)\,e_0=\lambda^{-\alpha}\). By compactness the convergence is uniform for \(\lambda\) in compact sets. So for \(G(n)=n^3\Phi(n)\)
\begin{equation}\label{eq:Gratio}
 \frac{G(n')}{G(n)}=(1+o(1))\Bigl(\frac{n'}n\Bigr)^{3-\alpha}\qquad\text{uniformly for }n\le n'\le2n,
\end{equation}
as \(n\to\infty\) through good scales. Let \(n\) be a large record, and let \(n_1\) be a maximum point of \(G\) on the integers in \([n,2n]\). As \(3-\alpha\ge2\), \eqref{eq:Gratio} gives \(n_1\ge\frac32n\), and \(n_1\) is a record. Let \(n\le n'\le n_1\) and \(n_0\le m\le n'\). If \(m\le n\), then \(G(m)\le G(n)\le2G(n')\). If \(m\ge n\), then \(G(m)\le(1+o(1))(m/n')^{3-\alpha}G(n')\le2G(n')\). So \(n'\) is good. We repeat this with \(n_1\) in place of \(n\). It follows that all large integers are good.

So the limits above hold for \(n\to\infty\) without restriction. In particular \eqref{eq:Fvalue} for \((V,0)\) and for \((o,k)\) with the same \(n\) gives \(F_{N,o,k}/F_N\to1\). Finally \eqref{eq:Fbound} is Lemma~\ref{lem:goodbound} with \eqref{eq:Fvalue}.
\end{proof}

\begin{corollary}\label{cor:distinct}
Let \(N\) be even, \(M/N\to\tau\), \((-1)^M=\epsilon\), and let \(S\) consist of \(p\) defects of any types, with \(\sum\sigma_i=0\), whose midpoints divided by \(N\) converge to points with distinct second coordinates. Then \(F_N^{-p}\zeta_{N,M}(S)\to\cE^\epsilon_\tau(w,\sigma)\). If \(M\) is even, then \(F_M^2/F_N^2\to\tau^{-\alpha}\), and \(F_N^{-p}\zeta_{N,M}(S)\to\cE_\tau(w,\sigma)\) also holds if the first coordinates are distinct.
\end{corollary}

\begin{proof}
In \eqref{eq:tracelimit} all constants are equal to \(\lim F_N/\phi\). This is the first statement. The second one is \eqref{eq:Fvalue} for two widths. For the last one rotate the torus. By the first statement and Lemma~\ref{lem:E}(c)
\begin{equation*}
 F_N^{-p}\,\zeta_{N,M}(S)=\Bigl(\frac{F_M}{F_N}\Bigr)^p\,F_M^{-p}\,\zeta_{M,N}(S')\longrightarrow\tau^{-p\alpha/2}\,\cE_{1/\tau}(w',\sigma)=\cE_\tau(w,\sigma).\qedhere
\end{equation*}
\end{proof}

\subsection{Defects at the same height}\label{ssec:ties}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:torus}}]
The second limit in \eqref{eq:torusmain} is in Corollary~\ref{cor:distinct}. If \(S\) is not neutral, both sides of the first limit are zero. Let \(S\) be neutral, and let the limit points \(w_i=(u_i,y_i)\) be distinct. Some of the \(y_i\) may be equal.

\emph{Strips.} We divide the defects into groups with equal \(y_i\). Around each group we choose a strip of rows of height of order \(N\) that contains the group in its interior at a distance of order \(N\) from its ends, such that the strips are disjoint and the gaps between them have heights of order \(N\). Let \(\cA\) be the matrix of a strip that contains a group of \(q\) defects, divided by \(\Lambda_0\) for each row of vertices and by \(F_N\) for each defect. For \(\varepsilon\ge0\) let \(\cA_\varepsilon\) be the same matrix after the \(i\)-th defect of the group was moved upwards by \(2\lfloor\varepsilon d_iN/2\rfloor\) rows, where \(d_1,\dots,d_q\) are distinct fixed numbers. Let \(\varepsilon_0>0\) be small. By \eqref{eq:HSdouble}, \eqref{eq:TrU} and \eqref{eq:Fbound},
\begin{equation}\label{eq:stripbound}
 \|\cA_\varepsilon\|_\HS\le C\qquad(0\le\varepsilon\le\varepsilon_0,\ N\ge N_0),
\end{equation}
because the \(2q\) defects on the doubled torus have mutual distances of order \(N\). The same bound holds for the matrix \(\cA'_\varepsilon\) that arises if \(l\) rows are removed at each end of the strip, where \(l/N\to s\) with a small \(s>0\).

\emph{Small horizontal shifts.} For an even integer \(m\) let \(\cT_m\cA=R_N^m\cA R_N^{-m}\), where \(R_N\) is the translation by one site. We claim that
\begin{equation}\label{eq:shiftcont}
 \lim_{v\to0}\ \limsup_{N\to\infty}\ \sup_{0\le\varepsilon\le\varepsilon_0}\ \sup_{m\text{ even},\,|m|\le vN}\|\cT_m\cA_\varepsilon-\cA_\varepsilon\|_\HS=0 .
\end{equation}
We have \(\cA_\varepsilon=U^l\cA'_\varepsilon U^l\). With the projection \(\Pi_D\) of Section~\ref{ssec:finite}, \(\|(1-\Pi_D)U^l\|\le\ee^{-Dl/N}\). So up to \(C\ee^{-sD/2}\) in the Hilbert--Schmidt norm we may replace \(\cA_\varepsilon\) by \(\Pi_D\cA_\varepsilon\Pi_D\). The translation commutes with \(\Pi_D\). By \inp{T3} it has on the range of \(\Pi_D\) the eigenvalues \((-1)^j\ee^{2\pi\ii(jk+\ell)/N}\) with bounded \(j,k,\ell\). As \(m\) is even, \(\|(R_N^m-1)\Pi_D\|\le C_D|m|/N\). So the limit superior in \eqref{eq:shiftcont} is at most \(C_Dv+C\ee^{-sD/2}\). Let first \(v\to0\) and then \(D\to\infty\).

\emph{Small vertical shifts.} Let \(\cD_\varepsilon=\cA_\varepsilon-\cA_0\). We claim that
\begin{equation}\label{eq:vertical}
 \lim_{\varepsilon\to0}\limsup_{N\to\infty}\|\cD_\varepsilon\|_\HS=0 .
\end{equation}
The limits \(u_1,\dots,u_q\) of the first coordinates in the group are distinct, because the points \(w_i\) are distinct. Fix a small \(v>0\) such that the \(2q\) numbers \(u_i\) and \(u_i+v\) are distinct modulo one, and let \(m\) be even with \(m/N\to v\). The scalar product
\begin{equation*}
 \Tr\bigl(\cD_\varepsilon^{\mathsf T}\,\cT_m\cD_\varepsilon\bigr)
\end{equation*}
is a combination of four terms \(\Tr(\cA_{\varepsilon'}^{\mathsf T}\,\cT_m\cA_{\varepsilon''})\) with \(\varepsilon',\varepsilon''\in\{0,\varepsilon\}\). Each of them is \(F_N^{-2q}\) times the correlation of \(2q\) defects on a torus of width \(N\) and even height, times a trace as in \eqref{eq:TrU}. The defects are the reflected group with reversed charges and the group shifted horizontally by \(m\). The torus closes without a twist, because \(\cT_m\) acts on both ends of the matrix. The first coordinates of all defects have distinct limits. So by Corollary~\ref{cor:distinct} each term converges as \(N\to\infty\), and the limit is a continuous function of \(\varepsilon',\varepsilon''\) near \(0\) by Lemma~\ref{lem:E}(a). In the combination with the signs \(+,-,-,+\) the limit tends to zero as \(\varepsilon\to0\). On the other hand
\begin{equation*}
 \bigl|\Tr(\cD_\varepsilon^{\mathsf T}\cT_m\cD_\varepsilon)-\|\cD_\varepsilon\|_\HS^2\bigr|\le\|\cD_\varepsilon\|_\HS\,\|\cT_m\cD_\varepsilon-\cD_\varepsilon\|_\HS .
\end{equation*}
By \eqref{eq:stripbound} and \eqref{eq:shiftcont} the limit superior of the right side as \(N\to\infty\) tends to zero as \(v\to0\), uniformly in \(\varepsilon\). So \eqref{eq:vertical} follows if first \(N\to\infty\), then \(\varepsilon\to0\), and then \(v\to0\).

\emph{Conclusion.} The number \(F_N^{-p}\zeta_{N,M}(S)\Tr U^M\) is the trace of the cyclic product of the matrices \(\cA\) of the groups and of the powers of \(U\) for the gaps. Replace \(\cA_0\) by \(\cA_\varepsilon\) in one group after the other. By \eqref{eq:stripbound}, \eqref{eq:vertical}, \(\|U\|\le1\) and the bound for \(\|U^l\|_\HS\) for one gap, the trace changes by an amount whose limit superior tends to zero as \(\varepsilon\to0\). For fixed small \(\varepsilon>0\) all defects have distinct limiting heights, and Corollary~\ref{cor:distinct} gives the limit \(\cE_\tau(w^\varepsilon,\sigma)\) for the shifted points \(w^\varepsilon\). By Lemma~\ref{lem:E}(a) it tends to \(\cE_\tau(w,\sigma)\) as \(\varepsilon\to0\).
\end{proof}

For later use we add the case of odd heights.

\begin{corollary}\label{cor:odd}
Let \(N\) be even, \(M\) odd and \(M/N\to\tau\). Let \(S\) consist of a source and a sink with scaled displacement \((u,s)\) that converges to a point with \(s\notin\tau\Z\). Then \(F_N^{-2}\zeta_{N,M}(S)\to\cE_\tau^-(u,s)\), where
\begin{equation}\label{eq:Eminus}
 \cE^-_\tau(u,s)=\left|\frac{2\pi\vartheta_1(u+\ii s|\ii\tau)}{\vartheta_1'(0|\ii\tau)}\right|^{-\alpha}\frac{\sum_k\ee^{-\theta(\tau k^2-2ks)}}{\sum_k\ee^{-\theta\tau k^2}}\ \frac{\sum_j(-1)^j\ee^{-\pi^2\tau j^2/\theta}\cos2\pi ju}{\sum_j(-1)^j\ee^{-\pi^2\tau j^2/\theta}} .
\end{equation}
For every \(d>0\) the numbers \(F_N^{-2}\zeta_{N,M}(S)\) are bounded uniformly over all pairs at distance at least \(dN\).
\end{corollary}

\begin{proof}
The limit is Corollary~\ref{cor:distinct}, and \eqref{eq:Eminus} follows from the computation in the proof of Lemma~\ref{lem:E}(b), which does not involve the sum over \(j\). For the bound, one of the two vertical gaps between the defects has at least \(M/2-C\) rows. So there is a strip with at most \(\frac34M\) rows that contains both defects at distance at least \(\frac M{16}\) from its ends. Let \(\cA\) be its matrix, divided by \(F_N^2\) and by \(\Lambda_0\) for each row. As in \eqref{eq:stripbound}, \(\|\cA\|_\HS\le C\), by \eqref{eq:Fbound} for four defects on a torus of even height. So \(F_N^{-2}\zeta_{N,M}(S)\Tr U^M=\Tr(\cA U^l)\le\|\cA\|_\HS\|U^l\|_\HS\le C\) with \(l\ge\frac M4-1\).
\end{proof}

\section{The plane}\label{sec:plane}

\subsection{Collars}\label{ssec:collars}

We recall the exploration of Section~T4.2. Let \(B\ge2\) be an integer, the \emph{threshold}, and let \(r\ge r_*\) with an absolute constant \(r_*\). A box \(Q_1\) with side of order \(r\) is chosen at a fixed place, and \(T(Q_1)\) is its reference height. A face \(z\in Q_{7r/4}(0)\setminus Q_{5r/4}(0)\) is \emph{bad} if \(|h(z)-T(Q_1)|>B\). The exploration \emph{from outside} at the scale \(r\) reveals all 8-connected sets of bad faces that touch the complement of \(Q_{7r/4}(0)\). It fails if one of them touches \(Q_{5r/4}(0)\). Otherwise let \(I\) be the component of the unrevealed part that contains \(Q_{5r/4}(0)\). The \emph{collar} \(\cC\) consists of the faces of \(I\) at distance at most three from the complement of \(I\). The exploration \emph{from inside} exchanges the roles of the two sides, and then \(I\) is the component that contains the complement of \(Q_{7r/4}(0)\). In Paper~\cite{PeiT} the box \(Q_1\) is on the side where the exploration starts. We take it of side \(\lfloor r/9\rfloor\) in \(Q_{2r}(0)\setminus Q_{7r/4}(0)\) for the exploration from outside, and in \(Q_{5r/4}(0)\setminus Q_{9r/8}(0)\) for the exploration from inside. Lemma~T4.3 says the following if the exploration does not fail.
\begin{itemize}
\item \(\cC\) is a connected set of faces that surrounds \(0\). It lies in \(Q_{7r/4+3}(0)\) outside \(Q_{5r/4-3}(0)\), and \(|h-T(Q_1)|\le B+4\) on \(\cC\).
\item No vertex touches both a face of \(I\setminus\cC\) and a face outside \(I\).
\item For a given set \(I_0\), the event \(\{I=I_0\}\) is determined by the differences of the heights outside \(I_0\) and on the collar of \(I_0\). By the definition only the heights in \(Q_{2r}(0)\setminus Q_{9r/8}(0)\) are used.
\end{itemize}
At a scale \(r\) we use the exploration from inside at the scale \(r\) and the exploration from outside at the scale \(4r\). So the first collar lies in \(Q_{2r}(0)\setminus Q_r(0)\), and the second one in \(Q_{8r}(0)\setminus Q_{4r}(0)\). If there are neutral defects in \(Q_{r/2}(0)\), then the differences of the heights outside \(Q_{r/2}(0)\) in a planar chart are single valued, and the explorations are defined.

\begin{lemma}\label{lem:fail}
There are \(C,a>0\) with the following property. Let \(N,M\) be even, let \(r\ge r_*\) be such that \(Q_{8r}(0)\) is small, and let \(S\) be a neutral set of defects in \(Q_{r/2}(0)\), possibly empty. Let \(E\) be the event that one of the two explorations at the scale \(r\) fails. Then
\begin{equation}\label{eq:fail}
 \zeta_{N,M}(S;\one_E)\le C\ee^{-aB}\ \max_\vartheta\,\zeta_{N,M}(S\cup\vartheta S)^{1/2},
\end{equation}
where \(\vartheta\) runs over the reflections in horizontal and vertical lines through centres of faces at distance between \(r\) and \(8r\) from \(0\).
\end{lemma}

\begin{proof}
Let the exploration from inside fail. Then there is an 8-connected set of bad faces of diameter at least \(\frac r2-2\) in \(Q_{7r/4}(0)\setminus Q_{5r/4}(0)\). Two faces that share a corner have heights that differ by at most two. As \(B\ge2\), the sign of \(h-T(Q_1)\) is constant on the set, say positive. We insert faces between diagonal steps and get a path \(\gamma\) of adjacent faces with \(h\ge T(Q_1)+B\) and diameter at least \(\frac r2-4\).

Let \(r_1=\lfloor r/64\rfloor\), and let \(\mathfrak Q\) be the set of the boxes of side \(r_1\) with centres in \(\lfloor r_1/2\rfloor\Z^2\) that lie in \(Q_{15r/8}(0)\setminus Q_{9r/8}(0)\). Every set of faces in \(Q_{29r/16}(0)\setminus Q_{19r/16}(0)\) or in \(Q_1\) of diameter at most \(r_1/4\) lies in a box of \(\mathfrak Q\), if we add to \(\mathfrak Q\) the boxes with these centres that meet \(Q_1\). Any two boxes in \(\mathfrak Q\) are joined by a chain of at most \(C\) boxes in \(\mathfrak Q\), such that two consecutive ones lie in a common box \(Q'\) of side \(2r_1\). These boxes \(Q'\) can be taken from a family \(\mathfrak Q'\) of at most \(C\) boxes that do not meet \(Q_{17r/16}(0)\). Suppose that \(\cD_{1/16}(Q')\le t\) for all \(Q'\in\mathfrak Q'\). Then the reference heights of two consecutive boxes differ by at most \(t+4\). The path that defines \(T(Q_1)\) and the path \(\gamma\) both contain pieces of diameter about \(r_1/4\), each of which lies in a box of \(\mathfrak Q\). On the first piece \(h\le T(Q_1)+2\) and on the second one \(h\ge T(Q_1)+B\). Comparing them with the reference heights of their boxes we get \(B\le C(t+1)\). So if the exploration fails, then \(\cD_{1/16}(Q')\ge aB-C\) for some \(Q'\in\mathfrak Q'\).

Two disjoint boxes are separated by a horizontal or a vertical line. So there is a line through centres of faces that separates \(Q'\) from \(Q_r(0)\), and the reflection in this line fixes a second line at half the length of the torus. As \(Q_{8r}(0)\) is small, \(Q'\) and \(S\) lie in different halves. By \eqref{eq:refl1} and \inp{T5}
\begin{equation*}
 \zeta_{N,M}\bigl(S;\one\{\cD_{1/16}(Q')\ge aB-C\}\bigr)\le\zeta_{N,M}(S\cup\vartheta S)^{1/2}\,C\ee^{-aB}
\end{equation*}
with new constants. The proof for the exploration from outside is the same at the scale \(4r\).
\end{proof}

For \(S=\emptyset\) this says that \(\PP(E)\le C\ee^{-aB}\). For \(E\) replaced by the certain event, \eqref{eq:refl1} gives \(\zeta_{N,M}(S)\le\zeta_{N,M}(S\cup\vartheta S)^{1/2}\) for the same \(\vartheta\).

\subsection{Exchange between two tori}\label{ssec:exchange}

\paragraph{Gap weights.} An \emph{inner datum} \(\mathsf u\) at the scale \(r\) consists of a set \(I^-\) that can occur in the exploration from inside at the scale \(r\), given by its complement, which is a subset of \(Q_{7r/4}(0)\), of its collar \(\cC^-\), and the heights on \(\cC^-\) up to an additive constant, with oscillation at most \(2B+8\). An \emph{outer datum} \(\mathsf v\) consists of \(I^+\), \(\cC^+\) and the heights on \(\cC^+\) up to an additive constant, for the exploration from outside at the scale \(4r\). We consider only data that occur for some height on \(Q_{8r}(0)\) without \(Q_r(0)\). The \emph{gap} is
\begin{equation*}
 G=(I^-\setminus\cC^-)\cap(I^+\setminus\cC^+).
\end{equation*}
Let \(\cK(\mathsf u,\mathsf v)\) be the sum over all heights on \(\cC^-\cup G\cup\cC^+\), up to one additive constant, that agree with \(\mathsf u\) on \(\cC^-\) and with \(\mathsf v\) on \(\cC^+\), each up to a constant, of the product of the weights of the vertices that touch a face of \(G\).

\begin{lemma}\label{lem:gapweights}
For every \(B\) there are \(D_B,R_B<\infty\) such that for \(r\ge R_B\), for inner data \(\mathsf u,\mathsf u'\) and outer data \(\mathsf v,\mathsf v'\) at the scale \(r\) all gap weights are positive and
\begin{equation}\label{eq:crossratio}
 \cK(\mathsf u,\mathsf v)\,\cK(\mathsf u',\mathsf v')\le D_B\,\cK(\mathsf u,\mathsf v')\,\cK(\mathsf u',\mathsf v).
\end{equation}
\end{lemma}

\begin{proof}
Let \(E(\mathsf u)\) be the event that the differences of the heights on \(\cC^-\) are those of \(\mathsf u\), and define \(E(\mathsf v)\) in the same way. We compute \(\Ppl(E(\mathsf u)\cap E(\mathsf v))\). Given the heights outside \(I^+\setminus\cC^+\), with the values of \(\mathsf v\) on \(\cC^+\), the conditional law inside is proportional to the product of the weights of the vertices that touch \(I^+\setminus\cC^+\), with a normalization that depends only on \(\mathsf v\). No vertex touches both a face of \(I^-\setminus\cC^-\) and a face outside \(I^-\). So the weight of the configurations in \(E(\mathsf u)\) is the product of \(\cK(\mathsf u,\mathsf v)\) and a factor \(a(\mathsf u)>0\), the sum over the heights on the faces that are not in \(I^-\). Hence
\begin{equation*}
 \Ppl(E(\mathsf u)\cap E(\mathsf v))=a(\mathsf u)\,\cK(\mathsf u,\mathsf v)\,b(\mathsf v)
\end{equation*}
with some \(b(\mathsf v)>0\). It is enough to show that
\begin{equation}\label{eq:twosided}
 D^{-1}\,\Ppl(E(\mathsf u))\,\Ppl(E(\mathsf v))\le\Ppl(E(\mathsf u)\cap E(\mathsf v))\le D\,\Ppl(E(\mathsf u))\,\Ppl(E(\mathsf v))
\end{equation}
with a constant \(D\) that depends only on \(B\), and that these probabilities are positive. The set \(\cC^-\) is connected, so the differences of the heights on it are determined by the heights modulo four. As the parities of the faces are given, \(E(\mathsf u)\) is the union of two events \(\{h\equiv\xi\text{ mod }4\text{ on }\cC^-\}\). The same holds for \(E(\mathsf v)\). 

These events have positive probability. By Lemma~T4.2 we have to show that the heights \(h\) on \(\cC^-\) given by \(\mathsf u\) extend to a height on the whole box \(Q_{8r}(0)\). This is not obvious, because \(\mathsf u\) may come from a configuration with defects in \(Q_{r/2}(0)\). As in the proof of Lemma~T4.2, an extension is \(\tilde h(y)=\min_z(h(z)+|y-z|_1)\), where \(z\) runs over \(\cC^-\), if \(|h(z)-h(z')|\le|z-z'|_1\) for all \(z,z'\in\cC^-\). Both sides have the same parity. If \(|z-z'|_1\ge2B+8\), this follows from the bound on the oscillation. If \(|z-z'|_1<2B+8\) and \(r\) is large, a shortest path of faces from \(z\) to \(z'\) stays in \(Q_{8r}(0)\setminus Q_r(0)\), where the height is defined and changes by one in each step. The same argument applies to \(\mathsf v\).

The sets \(\cC^\pm\) are connected, have diameter at least \(r\), lie in \(Q_{8r}(0)\), and are separated by a closed tube of quality \(\frac1{100}\) at the scale \(r\) in \(Q_{4r}(0)\setminus Q_{2r}(0)\), which is the same for all data. So Proposition~TB.1 with two sets and the oscillation bound \(2B+8\) gives \eqref{eq:twosided} for each of the four pairs of events. We add these inequalities.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.84,>={Stealth[length=2mm]}]
\begin{scope}[shift={(-6.1,0)}]
 \foreach \y in {-1,1} {\draw[gray] (-1.5,\y)--(1.5,\y);}
 \draw[gray] (0,1)--(0,1.8) (0,-1)--(0,-1.8) (-1.5,1.8)--(-1.5,-1.8) (1.5,1.8)--(1.5,-1.8);
 \draw[very thick,pluscol,->] (0,0)--(0,0.95);
 \draw[very thick,pluscol,->] (0,0)--(0,-0.95);
 \fill[pluscol] (0,0) circle (2.4pt);
 \draw[->,minuscol,thick] (0.6,0.16) arc (15:345:0.62);
 \node at (1.1,0.42) {\(0\)};
 \node at (-1.1,0) {\(1\)};
 \node at (1.1,-0.42) {\(2\)};
 \node at (0,-2.45) {\small a source};
\end{scope}
\foreach \s/\n in {0/0,5.2/1} {
 \begin{scope}[shift={(\s,0)}]
  \fill[pluscol!10] (-2.05,-2.05) rectangle (2.05,2.05);
  \draw[pluscol!55!black,fill=pluscol!38] (-1.62,-1.58) rectangle (1.58,1.62);
  \fill[white] (-1.45,-1.42) rectangle (1.42,1.45);
  \draw[pluscol!55!black] (-1.45,-1.42) rectangle (1.42,1.45);
  \draw[pluscol!55!black,fill=pluscol!38] (-0.92,-0.88) rectangle (0.9,0.93);
  \fill[pluscol!10] (-0.75,-0.72) rectangle (0.73,0.76);
  \draw[pluscol!55!black] (-0.75,-0.72) rectangle (0.73,0.76);
  \draw[thick] (-2.05,-2.05) rectangle (2.05,2.05);
  \node at (1.17,0) {\small\(G\)};
  \node at (0,-2.45) {\small\(\TT^{\n}\)};
 \end{scope}}
\fill[pluscol] (-0.3,0.2) circle (2pt) (0.25,-0.3) circle (2pt);
\draw[<->,thick,minuscol] (1.62,0) to[bend left=28] (3.58,0);
\end{tikzpicture}
\caption{Left: a source on a vertical edge. The height increases by two around its midpoint. Right: the two tori with the inner and the outer collar (dark) at one good scale. The configuration in the gap \(G\) between the collars is free, given the data on the collars. The innermost parts can be exchanged at the cost of a change of the two gap weights.}
\label{fig:collars}
\end{figure}

\paragraph{Two sheets.} Let \(\TT^0\) and \(\TT^1\) be two tori with even sides that are at least \(L\). Let \(S\) be a neutral set of defects in \(Q_{r_0/2}(0)\) with \(r_0\ge\max(r_*,R_B)\). Let \(r_i=16^ir_0\), and let \(J\) be the largest integer such that \(Q_{8r_J}(0)\) is small in both tori. We identify the boxes \(Q_{8r_J}(0)\) in the two tori. So \(J\ge\log_{16}(L/r_0)-C\). Consider pairs of configurations, one on \(\TT^0\) and one on \(\TT^1\). In \emph{system 0} the defects \(S\) are on \(\TT^0\), and there are no defects on \(\TT^1\). In \emph{system 1} the defects are on \(\TT^1\). We divide the weights by \(Z_{\TT^0}Z_{\TT^1}\). So the total weights of the two systems are \(\zeta_{\TT^0}(S)\) and \(\zeta_{\TT^1}(S)\). For a pair of configurations we call \(i\in\{1,\dots,J\}\) \emph{good} if on both tori both explorations at the scale \(r_i\) do not fail. Let \(\cW_0(\cS)\) and \(\cW_1(\cS)\) be the total weights of the pairs of configurations for which \(\cS\) is the set of good \(i\).

\begin{lemma}\label{lem:exchange}
Let \(\varrho_B=(D_B-1)/(D_B+1)<1\). For every \(\cS\subset\{1,\dots,J\}\)
\begin{equation}\label{eq:exchange}
 |\cW_0(\cS)-\cW_1(\cS)|\le\varrho_B^{|\cS|}\,\bigl(\cW_0(\cS)+\cW_1(\cS)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
The proof is that of Lemma~T6.5, with collars in place of cuts. Let \(\cS=\{i_1<\dots<i_m\}\) with \(m\ge1\). At the scale \(r_{i_l}\) let \(\mathsf u_l=(\mathsf u_l^0,\mathsf u_l^1)\) be the inner data and \(\mathsf v_l=(\mathsf v_l^0,\mathsf v_l^1)\) the outer data on the two tori. The collars cut each configuration into an innermost part, the gaps at the good scales, the parts from the outer collar at \(r_{i_l}\) to the inner collar at \(r_{i_{l+1}}\), and an outermost part. The collars belong to both adjacent parts, see Figure~\ref{fig:collars}.

\emph{Heights and weights.} The collars are connected. So the heights on the parts, each up to a constant, determine the heights on the whole up to one constant, if they agree on the collars up to constants. In the innermost part, which contains the defects, and in the outermost part, which winds around the torus, the height is multivalued, and there we use the arrows. The arrows on a collar determine its heights up to a constant. No vertex touches both a face of \(I\setminus\cC\) and a face outside \(I\). So a vertex that touches a face of a gap touches no other faces than those of the gap and of its two collars, and its weight is in the factor \(\cK\). The two collars at a scale \(r\) have a distance of at least \(r\). So a vertex that touches no face of a gap touches only faces of one of the other parts. Hence every vertex weight belongs to exactly one part.

\emph{Measurability.} The inner collar at the scale \(r_{i_l}\) is determined by the differences of the heights on this collar and outside \(I^-\), and these faces belong to the part before the gap. In the same way the outer collar is determined by the heights in the part after the gap. The explorations at a scale \(r_i\) that is not good use only heights in \(Q_{8r_i}(0)\setminus Q_{9r_i/8}(0)\). As \(r_{i+1}=16r_i\), these faces belong to one part. So the configuration in a gap is subject to no other condition than the data on its two collars. Therefore
\begin{equation*}
 \cW_0(\cS)=\sum_{\mathsf u,\mathsf v}L_0(\mathsf u_1)\prod_{l=1}^m\cK_l^0\prod_{l<m}L_l(\mathsf v_l,\mathsf u_{l+1})\,L_m(\mathsf v_m),\qquad
 \cK_l^s=\cK(\mathsf u_l^0,\mathsf v_l^s)\,\cK(\mathsf u_l^1,\mathsf v_l^{1-s}).
\end{equation*}
Here \(L_0(\mathsf u_1)\) is the weight of the pair of innermost parts with the defects \(S\) in the part \(0\). The number \(L_l(\mathsf v_l,\mathsf u_{l+1})\) is the weight of the pairs of parts between the scales \(r_{i_l}\) and \(r_{i_{l+1}}\), and \(L_m(\mathsf v_m)\) is the weight of the pair of outermost parts in \(\TT^0\) and \(\TT^1\). In all these sums we require that the explorations give the prescribed collars and that no scale between the good ones, before the first or after the last one is good. The last requirement concerns the two parts jointly and is symmetric in them.

Let \(\mathsf t\) be the exchange of the two entries of a pair. For \(1\le l<m\) the two parts lie in \(Q_{8r_J}(0)\), where the two tori look the same. So \(L_l(\mathsf t\mathsf v,\mathsf t\mathsf u)=L_l(\mathsf v,\mathsf u)\). In system~1 the innermost part with the defects is connected with the outermost part of \(\TT^1\). After exchanging the names of the two parts at all other places we get \(\cW_1(\cS)\) from the formula for \(\cW_0(\cS)\) if we replace \(L_m(\mathsf v_m)\) by \(L_m(\mathsf t\mathsf v_m)\).

For \(s\in\{0,1\}^m\) let
\begin{equation*}
 \Sigma(s)=\sum_{\mathsf u,\mathsf v}L_0(\mathsf u_1)\prod_{l=1}^m\cK_l^{s_l}\prod_{l<m}L_l(\mathsf v_l,\mathsf u_{l+1})\,L_m(\mathsf v_m).
\end{equation*}
Put \(q_1=0\) and \(q_{l+1}=q_l+s_l\) modulo two, and replace \(\mathsf u_l\) by \(\mathsf t^{q_l}\mathsf u_l\) and \(\mathsf v_l\) by \(\mathsf t^{q_{l+1}}\mathsf v_l\) in the sum. Then \(\cK_l^{s_l}\) becomes \(\cK_l^0\), the factors \(L_0\) and \(L_l\), \(l<m\), do not change, and the last factor becomes \(L_m(\mathsf t^{q_{m+1}}\mathsf v_m)\). So \(\Sigma(s)=\cW_0(\cS)\) if \(s_1+\dots+s_m\) is even and \(\Sigma(s)=\cW_1(\cS)\) if it is odd. Summing over \(s\), with and without the sign \((-1)^{s_1+\dots+s_m}\), gives
\begin{equation*}
 2^{m-1}\bigl(\cW_0(\cS)\mp\cW_1(\cS)\bigr)=\sum_{\mathsf u,\mathsf v}L_0(\mathsf u_1)\prod_{l=1}^m(\cK_l^0\mp\cK_l^1)\prod_{l<m}L_l(\mathsf v_l,\mathsf u_{l+1})\,L_m(\mathsf v_m).
\end{equation*}
By \eqref{eq:crossratio} the quotient \(\cK_l^0/\cK_l^1\) is in \([D_B^{-1},D_B]\), so \(|\cK_l^0-\cK_l^1|\le\varrho_B(\cK_l^0+\cK_l^1)\). All other factors are nonnegative.
\end{proof}

\begin{proposition}\label{prop:twotori}
There are \(C,a>0\) such that for \(\TT^0,\TT^1,S,B,J\) as above with \(J\ge1\)
\begin{equation}\label{eq:twotori}
 |\zeta_{\TT^0}(S)-\zeta_{\TT^1}(S)|\le\varrho_B^{J/2}\bigl(\zeta_{\TT^0}(S)+\zeta_{\TT^1}(S)\bigr)+C\ee^{-aB}\,\mathfrak m,\qquad\mathfrak m=\max_{i,\vartheta}\,\zeta_{\TT^i}(S\cup\vartheta S)^{1/2},
\end{equation}
where \(\vartheta\) runs over the reflections of \(\TT^i\) in horizontal and vertical lines through centres of faces at distance between \(r_0\) and \(8r_J\) from \(0\).
\end{proposition}

\begin{proof}
We sum \eqref{eq:exchange} over all \(\cS\). The sets with \(|\cS|\ge J/2\) give the first term. For the other sets more than \(J/2\) of the scales are not good. By Lemma~\ref{lem:fail} the weight in system~0 of the pairs for which \(i\) is not good is at most
\begin{equation*}
 \zeta_{\TT^0}(S;\one_{E_i})+\zeta_{\TT^0}(S)\,\PP_{\TT^1}(E_i)\le C\ee^{-aB}\,\mathfrak m,
\end{equation*}
because \(\zeta_{\TT^0}(S)\le\mathfrak m\). By Markov's inequality \(\sum_{|\cS|<J/2}\cW_0(\cS)\le\frac2J\sum_{i\le J}C\ee^{-aB}\mathfrak m\). The same holds for system~1.
\end{proof}

\subsection{Proof of the theorem in the plane}\label{ssec:planeproof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:plane}}]
(a) If \(S\) is not neutral, all correlations are zero. Let \(S\) be neutral. We have \(\mathfrak m\le1\) by Lemma~\ref{lem:loops}(a). For fixed \(B\) and \(r_0\) let the sides of both tori be at least \(L\), and let \(L\to\infty\). Then \(J\to\infty\), and by \eqref{eq:twotori} the limit superior of \(|\zeta_{\TT^0}(S)-\zeta_{\TT^1}(S)|\) is at most \(C\ee^{-aB}\). As \(B\) is arbitrary, the correlations have a limit \(\zpl(S)\).

(b) and (c). By Lemma~\ref{lem:loops}(d), \(\beta(r)>0\). Let \(z_i\), \(\sigma_i\) and \(S_R\) be as in (c), and let \(\rho_0=1+\max_i|z_i|\). Let \(0<t<1\) and let \(N\) be even with \(R/N\to t\) as \(R\to\infty\). We apply Proposition~\ref{prop:twotori} to \(\TT^0=\TT_{N,N}\) and \(\TT^1=\TT_{N',N'}\) with even \(N'\ge N\), and we let \(N'\to\infty\) for fixed \(R\) and \(N\). Let \(r_0=2\rho_0R\). For \(t\) small and \(R\) large \(J\ge J(t)\), where \(J(t)\to\infty\) as \(t\to0\).

\emph{The bound for \(\mathfrak m\).} The defects \(S\cup\vartheta S\) have mutual distances at least \(\delta R\), where \(\delta>0\) depends only on the points \(z_i\), because the lines have distance at least \(\frac12r_0\) from \(S\). By Proposition~\ref{prop:many} for square tori and \(2p\) defects, and by Lemma~\ref{lem:allgood}, for large \(R\)
\begin{equation*}
 \mathfrak m\le C\,\Phi(\lfloor\kappa\delta R\rfloor)^{p/2}\le C_z\,\Phi(R)^{p/2},
\end{equation*}
where \(C_z\) does not depend on \(t\), \(B\), \(N\) and \(N'\). As \(\zeta_{\TT^i}(S_R)\le\mathfrak m\), we get
\begin{equation}\label{eq:torusplane}
 \limsup_{R\to\infty}\Phi(R)^{-p/2}\bigl|\zeta_{N,N}(S_R)-\zpl(S_R)\bigr|\le C_z\bigl(2\varrho_B^{J(t)/2}+C\ee^{-aB}\bigr).
\end{equation}

\emph{The limit.} By \eqref{eq:Fvalue} with \(n=R\) and \(x=\lim N/(4q_0R)=1/(4q_0t)\), and by Theorem~\ref{thm:torus},
\begin{equation*}
 \lim_{R\to\infty}\Phi(R)^{-p/2}\,\zeta_{N,N}(S_R)=\Bigl(\frac{(4q_0t)^\alpha}{e_0}\Bigr)^{p/2}\cE_1(tz,\sigma).
\end{equation*}
By Lemma~\ref{lem:E}(d) and \(\sum_{i<j}\sigma_i\sigma_j=-\frac p2\) the right side tends, as \(t\to0\), to
\begin{equation*}
 b_0^{p/2}\prod_{i<j}|z_i-z_j|^{\alpha\sigma_i\sigma_j},\qquad b_0=\frac1{e_0}\Bigl(\frac{2q_0}\pi\Bigr)^\alpha .
\end{equation*}
In \eqref{eq:torusplane} let first \(t\to0\) and then \(B\to\infty\). It follows that
\begin{equation}\label{eq:planephi}
 \Phi(R)^{-p/2}\,\zpl(S_R)\longrightarrow b_0^{p/2}\prod_{i<j}|z_i-z_j|^{\alpha\sigma_i\sigma_j}.
\end{equation}

For \(p=2\), \(z_1=(0,0)\) and \(z_2=(1,0)\) this is \(\beta(R)/\Phi(R)\to b_0\). With Lemma~\ref{lem:allgood} we get \eqref{eq:regvar}. If \(r/N\to\rho\), then \eqref{eq:Fvalue} gives \(F_N^2/\Phi(r)\to(4q_0\rho)^\alpha/e_0\), so \(\beta(r)/F_N^2\to b_0e_0(4q_0\rho)^{-\alpha}=(2\pi\rho)^{-\alpha}\). Dividing \eqref{eq:planephi} by \(\beta(R)^{p/2}\) gives (c).
\end{proof}

\section{The chain and the constant}\label{sec:chain}

\subsection{Spin flips}\label{ssec:flips}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:chain}(a),(b)}]
Let \(x_1,\dots,x_p\) be distinct sites and \(\cO=\prod_iS^{\sigma_i}_{x_i}\). On the torus \(\TT_{N,M}\) let \(S\) consist of defects with charges \(\sigma_i\) on the vertical edges in the columns \(x_i\) of one row. The matrix \(\cO\) flips the arrows at these edges, so for even \(M\)
\begin{equation}\label{eq:Ozeta}
 \zeta_{N,M}(S)=\frac{\Tr(T^M\cO)}{\Tr T^M}\longrightarrow\langle v_0,\cO v_0\rangle\qquad(M\to\infty)
\end{equation}
by \inp{T4}. Let \(\mathsf G=\prod_{j\text{ odd}}2S^z_j\). By \inp{T12} the lowest state of \(\cH_N\) with \(\sum_jS^z_j=0\) is \(\mathsf Gv_0\). As \(\mathsf G^{-1}S_x^\pm\mathsf G=(-1)^xS_x^\pm\),
\begin{equation}\label{eq:Marshall}
 \langle\cO\rangle_N=\prod_i(-1)^{x_i}\,\langle v_0,\cO v_0\rangle .
\end{equation}
In Theorem~\ref{thm:plane}(a) the limit exists for \(N,M\to\infty\) in any way. So we may first let \(M\to\infty\) and then \(N\to\infty\). Hence
\begin{equation*}
 \prod_i(-1)^{x_i}\,\langle\cO\rangle=\zpl(S).
\end{equation*}
In particular \(t(r)=\beta(r)\). Now (a) is Theorem~\ref{thm:plane}(b) with \(\alpha=1/(2K)\), and (b) is Theorem~\ref{thm:plane}(c) for points \(z_i\) on a horizontal line. If \(\sum_i\sigma_i\ne0\), then \(\langle\cO\rangle_N=0\).
\end{proof}

\begin{proof}[Proof of the first part of Corollary~\textup{\ref{cor:ring}}]
By \eqref{eq:Marshall} we have to find the limit of \(F_N^{-p}\langle v_0,\cO v_0\rangle\). Let \(l=N\) and \(X=F_N^{-p}U^l\cO U^l\). As \(Uv_0=v_0\), \(F_N^{-p}\langle v_0,\cO v_0\rangle=\langle v_0,Xv_0\rangle=\Tr(X\Pi_0)\). By \eqref{eq:HSdouble}, \eqref{eq:TrU} and \eqref{eq:Fbound} for \(2p\) defects, \(\|X\|_\HS\le C\). Let \(j\) be even with \(j/N\to\tau'\ge T_0+1\). By \inp{T4}
\begin{equation*}
 \bigl|\Tr(X\Pi_0)-\Tr(XU^j)\bigr|\le\|X\|_\HS\,\|U^j-\Pi_0\|_\HS\le C\ee^{-b\tau'},\qquad|\Tr U^{j+2l}-1|\le C\ee^{-b\tau'} .
\end{equation*}
Moreover \(\Tr(XU^j)=F_N^{-p}\zeta_{N,j+2l}(S)\Tr U^{j+2l}\), and by Theorem~\ref{thm:torus} \(F_N^{-p}\zeta_{N,j+2l}(S)\to\cE_{\tau'+2}(w,\sigma)\) with \(w_i=(u_i,0)\). Let first \(N\to\infty\) and then \(\tau'\to\infty\), and use Lemma~\ref{lem:E}(e).
\end{proof}

\subsection{The constant at \texorpdfstring{\(\Delta=-\frac12\)}{Delta = -1/2}}\label{ssec:constant}

In this subsection \(c=\sqrt3\), so \(\Delta'=\frac12\), \(\theta=\frac{2\pi}3\) and \(\alpha=\frac23\).

The matrix element \(F_N\) is known in closed form for odd rings, not for even rings. For odd \(L\) let \(v_\pm\) be the positive lowest states with \(\sum_jS^z_j=\pm\frac12\) of the operator \(-\sum_j(S_j^xS^x_{j+1}+S_j^yS^y_{j+1}-\frac12S^z_jS^z_{j+1})\) on the ring of \(L\) sites. By \cite[Theorem~1]{PeiO}, which proves Conjecture~7 of Razumov and Stroganov \cite{RS},
\begin{equation}\label{eq:oddring}
 \langle v_+,S_0^+v_-\rangle=\frac1L\prod_{k=1}^{(L-1)/2}\frac{3k+1}{3k-1}=\kappa L^{-1/3}(1+o(1)).
\end{equation}
Fendley and Hagendorf \cite[p.~4]{FH} had found \(0.95527\,L^{-1/3}\) by a fit to values on finite rings of odd length.
The passage from odd to even rings is \cite[Theorem~3]{PeiO}. It is stated under hypotheses (S1) to (S4) on the six-vertex model on tori of even width \(N\), see \cite[Section~7.1]{PeiO}. The number \(\eta\) there is our \(\alpha\), and the unit of defect strength there is our \(F_N\). Part (ii) of that theorem uses (S1), (S2) and (S3) for its statements on even rings. We verify these three hypotheses.

\begin{description}
\item[\inp{S1}] \emph{\(\ee^{-fNM}Z_{N,M}\) converges to the partition function of the compactified free field, for \(M\) of either parity, with the sign \((-1)^j\) in the sum over \(j\) for odd \(M\).} This is \inp{T1}, because \(\pi\alpha=\theta\).
\item[\inp{S2}] \emph{For a source and a sink on two edges of the same direction with the displacement \((Nu,Ns)\) the numbers \(F_N^{-2}\zeta_{N,M}\) are bounded uniformly over pairs at distance at least \(dN\), and they converge to \(\cE_\tau(u,s)\) for even \(M\) and to \eqref{eq:Eminus} for odd \(M\) if \((u,s)\) converges to a point different from the origin. For odd \(M\) the limit is only required if the limit of \(s\) is not in \(\tau\Z\).} For even \(M\) this is Theorem~\ref{thm:torus} and \eqref{eq:Fbound}. For odd \(M\) it is Corollary~\ref{cor:odd}. For a source at \(0\) and a sink at \((u,s)\) we have \(\mathsf Y=-s\) and \(\mathsf U=-u\), so \eqref{eq:E} is the function in \cite{PeiO}.
\item[\inp{S3}] \emph{For even \(M\) and four defects on vertical edges with mutual distances at least \(dN\), \(\zeta_{N,M}(S)\le CF_N^4\).} This is \eqref{eq:Fbound} with \(p=4\).
\end{description}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:constant}}, of Theorem~\textup{\ref{thm:chain}(c)} and of the second part of Corollary~\textup{\ref{cor:ring}}]
We have verified the hypotheses of \cite[Theorem~3(ii)]{PeiO} for even rings. So \(N^{1/3}F_N\to\kappa\) as \(N\to\infty\) through even numbers. For the convenience of the reader we recall the idea. A torus of even width \(N\) and odd height \(M\) is read in its other direction, as a torus of odd width \(M\). There the largest eigenvalue of the transfer matrix is attained in the two blocks \(\sum_jS^z_j=\pm\frac12\), and for \(N/M\) large the correlation of a source and a sink, averaged over their positions, is close to the square of the matrix element \eqref{eq:oddring}. In the first direction the same number is given by (S2) in units of \(F_N\). This gives \(F_{M+1}/\langle v_+,S_0^+v_-\rangle\to1\) for odd \(M\).

Let \(R\to\infty\) and let \(N\) be even with \(R/N\to1\). By Theorem~\ref{thm:plane}(b), \(\beta(R)/F_N^2\to(2\pi)^{-2/3}\). So \(R^{2/3}\beta(R)\to\kappa^2(2\pi)^{-2/3}\). With \(\Gamma(\frac43)=\frac13\Gamma(\frac13)\),
\begin{equation*}
 \kappa^2(2\pi)^{-2/3}=2^{-4/3}\,\frac{9\,\Gamma(\frac23)^2}{\Gamma(\frac13)^2}\,(2\pi)^{-2/3}=\frac{9\,\Gamma(\frac23)^2}{4\,\pi^{2/3}\,\Gamma(\frac13)^2}=A .
\end{equation*}
The statement for \(\zpl(S_R)\) follows from Theorem~\ref{thm:plane}(c). As \(t(r)=\beta(r)\), this also proves Theorem~\ref{thm:chain}(c). Finally, for \(p=2\) and \(u_1-u_2=\pm u\) the first part of Corollary~\ref{cor:ring} gives \(N^{2/3}(-1)^r\langle S_0^+S_r^-\rangle_N\to\kappa^2(2\sin\pi u)^{-2/3}=A(\pi/\sin\pi u)^{2/3}\).
\end{proof}

\begin{remark}
The hypothesis (S4) of \cite{PeiO} concerns the comparison of the ring with the infinite chain. We do not need it, because Theorem~\ref{thm:plane} contains the relation between \(\beta(R)\) and \(F_N\). For \(\sqrt3<c<2\) we know of no product formula for a matrix element of this kind. Kitanine, Maillet and Terras \cite{KMT} express such matrix elements on finite rings by determinants in the Bethe roots, but we know of no proof of the asymptotics of \(F_N\) from them. A proof that \(N^{\alpha/2}F_N\) converges would give a power law in Theorem~\ref{thm:chain}(a).
\end{remark}

\begin{remark}
We computed \(N^{1/3}F_N\) at \(\Delta'=\frac12\) for even \(N\le20\) from the lowest eigenvectors of \eqref{eq:Ham}. The values lie below \(\kappa=0.95527\) for \(N\le14\) and slightly above it for \(N=16,18,20\), with \(0.95533\), \(0.95542\) and \(0.95547\). Extrapolations with several forms of the corrections agree with the limit \(\kappa\) up to \(3\cdot10^{-4}\). In \cite{PeiO} we remarked, from a table that ends at \(N=14\), that even and odd rings approach \(\kappa\) from two sides. This already fails at \(N=16\). No proof uses the remark or these numbers.
\end{remark}

\bigskip
\noindent\textbf{Use of AI.} Anthropic's Claude developed the proofs, checked the inputs described in Section~\ref{sec:intro}, searched the literature and prepared the manuscript under the author's direction. Numerical computations on small tori and rings tested the limit formulas. A separate instance of Claude, which took no part in the writing, reviewed the paper. These checks are not a substitute for review by a human referee. No human referee has checked this paper.

\end{document}